\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,hmargin=28mm,vmargin=28mm,footskip=25pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks,bookmarksnumbered,bookmarksopen,bookmarksopenlevel=1]{hyperref}
\usepackage{bookmark}
\makeatletter
\newcommand{\resultbookmark}[2]{%
  \@ifundefined{r@#1}{}{%
    \bookmark[level=2,dest=\getrefbykeydefault{#1}{anchor}{}]{#2 \getrefnumber{#1}}}}
\makeatother
\hypersetup{
  pdftitle={Polynomial growth for harmonic functions and the Poisson equation},
  pdfauthor={Chang Li and Junyuan Wang},
  pdfsubject={Nonnegative Ricci curvature and periodic approximation at infinity},
  pdfkeywords={harmonic functions, polynomial growth, Ricci curvature, elliptic equations, homogenization}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Ric}{\operatorname{Ric}}
\newcommand{\AVR}{\operatorname{AVR}}
\newcommand{\Vol}{\operatorname{Vol}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\dd}{\mathrm d}
\newcommand{\R}{\mathbb R}
\newcommand{\Sph}{\mathbb S^m}
\newcommand{\cH}{\mathcal H}
\newcommand{\cK}{\mathcal K}
\newcommand{\cR}{\mathcal R}
\newcommand{\Id}{\mathrm{Id}}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\diver}{div}
\DeclareMathOperator{\spanof}{span}
\newcommand{\loc}{\mathrm{loc}}
\newcommand{\normav}[2]{\|#1\|_{\underline L^2(#2)}}
\newcommand{\avint}{\mathop{\mathpalette\avgintaux\relax}\nolimits}
\newcommand{\avgintaux}[2]{%
  \vcenter{\hbox{\ooalign{%
    $\mathsurround=0pt#1\int$\cr
    \hidewidth$\mathsurround=0pt#1-$\hidewidth\cr}}}}
\allowdisplaybreaks[1]
\title[Polynomial growth for harmonic functions]{Polynomial growth for harmonic functions\\ and the Poisson equation}

\author{Chang Li}
\address[Chang Li]{School of Mathematics, Renmin University of China,
Beijing 100872, China}
\email{\href{mailto:chang_li@ruc.edu.cn}{chang\_li@ruc.edu.cn}}

\author{Junyuan Wang}
\address[Junyuan Wang]{\textls[-15]{School of Mathematical Sciences, Zhejiang University,
Hangzhou~310058,~China}}
\email{\href{mailto:wangjunyuan@zju.edu.cn}{wangjunyuan@zju.edu.cn}}

\date{}
\subjclass[2020]{Primary 53C21, 35B53. Secondary 31C12, 35J15, 35B27}
\keywords{Polynomial growth, harmonic functions, Poisson equation, nonnegative Ricci curvature, periodic homogenization}

\begin{document}
\lefthyphenmin=3\righthyphenmin=3
\hyphenpenalty=200
\begin{abstract}
We disprove three folklore conjectures on solutions of polynomial growth to
elliptic equations and establish a positive result for operators
in divergence form.
For each $n\geq3$ we construct a smooth complete metric $g$ on $\R^n$
with nonnegative Ricci curvature and Euclidean volume growth for which
every harmonic function of polynomial growth is constant and
$\Delta_g u=1$ has no solution of polynomial growth. Both conclusions
also hold for a uniformly elliptic operator in divergence form with
real analytic coefficients whose derivatives of every order are
globally bounded.

For symmetric uniformly elliptic operators in divergence form,
we show that sufficiently accurate periodic approximation at infinity
implies the Euclidean dimension formula for harmonic functions at
any prescribed noninteger growth order $d>0$. We also solve the
Poisson equation at the same order for right-hand sides $f+\diver F$,
where $f$ and $F$ have growth of order at most $d-2$ and $d-1$,
respectively.
\end{abstract}
\maketitle
\pagestyle{plain}

\vspace{-22pt}
\enlargethispage{6pt}
\section{Introduction}\label{sec:intro}

The growth of harmonic functions on a complete manifold is closely
related to its geometry at infinity. On $\R^n$, the entire harmonic
functions of growth at most $d\geq0$ are precisely the harmonic
polynomials of degree at most $\lfloor d\rfloor$. In polar coordinates
they have the form
\[
 u(r\theta)=\sum_{j=0}^{\lfloor d\rfloor}r^jY_j(\theta),
 \qquad -\Delta_{\mathbb S^{n-1}}Y_j=j(j+n-2)Y_j .
\]
The spectrum of the sphere thus determines the growth orders and their multiplicities.

Let $(M^n,g)$ be a connected complete noncompact Riemannian manifold
without boundary. We take $\Delta_g=\operatorname{div}_g\nabla_g$ and
write
\[
 \cH_d(M,g)=\{u\in C^\infty(M,\R):\Delta_g u=0,\quad
 |u(x)|\leq C_u(1+d_g(o,x))^d\},\qquad d\geq0 .
\]
The choice of $o\in M$ is immaterial. When $\Ric_g\geq0$, the
Bishop--Gromov volume comparison theorem gives the existence of
\[
 \AVR(M,g)=\lim_{R\to\infty}\frac{\Vol_g B_g(o,R)}{\omega_n R^n},
\]
where $\omega_n$ is the volume of the Euclidean unit ball. We say
that $M$ has Euclidean, or maximal, volume growth if $\AVR(M,g)>0$.

Assume $\Ric_g\geq0$. Yau \cite{Yau} proved that every positive
harmonic function on $M$ is constant. Cheng \cite{Cheng} deduced
the same conclusion for harmonic functions of sublinear growth
from the gradient estimate of Cheng and Yau \cite{CY}. The first
order at which nonconstant functions can occur is therefore $d=1$.
Li and Tam \cite{LT89} proved that
\[
 \Vol_g B_g(o,R)=O(R^k)\quad\Longrightarrow\quad
 \dim\cH_1(M,g)\leq k+1 .
\]
In particular, $\dim\cH_1(M,g)\leq n+1$. Cheeger, Colding and
Minicozzi \cite{CCM} showed that if $\dim\cH_1(M,g)=k+1$, then
every tangent cone at infinity splits off $\R^k$ isometrically.
Equality in the bound $n+1$ characterizes Euclidean space.

For higher growth orders, Li and Tam \cite{LT91} obtained upper
and lower bounds for $\dim\cH_d$ on complete surfaces of finite
total curvature. In arbitrary dimension, Colding and Minicozzi
proved Yau's conjecture \cite[Problem~48]{Yau94} that $\cH_d(M,g)$
is finite dimensional for each $d$. They first treated the case
of Euclidean volume growth \cite{CMcone}, using the structure of
tangent cones at infinity. Their subsequent proof \cite{CM1997}
requires only volume doubling and a uniform Neumann--Poincar\'e
inequality. Colding and Minicozzi \cite{CMW} and Li \cite{Li}
obtained the bound
\[
 \dim\cH_d(M,g)\leq C_n d^{n-1}\qquad(d\geq1),
\]
with the same power of $d$ as on $\R^n$.

Even the existence of one nonconstant harmonic function of
polynomial growth can force a splitting of $M$ itself. Sormani
\cite{Sormani} proved that if $M$ has at most linear volume growth
and admits such a function, then $M$ splits isometrically as
$\R\times N$.

On a K\"ahler manifold the real and imaginary parts of a
holomorphic function are harmonic. It is therefore natural to
compare $\cH_d$ with the space $\mathcal O_d$ of holomorphic
functions of growth at most $d$. Let $(X^m,h)$ be a complete
noncompact K\"ahler manifold of complex dimension $m$ with
nonnegative holomorphic bisectional curvature. Under the additional
assumption of maximal volume growth, Ni \cite{Ni04} proved that
\[
 \dim_{\mathbb C}\mathcal O_d(X)\leq
 \dim_{\mathbb C}\mathcal O_d(\mathbb C^m)
 =\binom{m+\lfloor d\rfloor}{m}.
\]
Chen, Fu, Yin and Zhu \cite{CFYZ} removed the volume hypothesis
and showed that equality for one positive integer $d$ characterizes
$\mathbb C^m$ up to holomorphic isometry.

The algebra $\bigcup_{d\geq0}\mathcal O_d(X)$ plays a central
role in the uniformization problem. Under positive bisectional curvature,
maximal volume growth and quadratic decay of the scalar curvature,
Mok \cite{Mok} used functions in this algebra to embed $X$ as an
affine algebraic variety. With maximal volume growth and bounded
nonnegative bisectional curvature, Ni \cite{Ni05} proved the
existence of $m$ algebraically independent holomorphic functions
of polynomial growth. Gang Liu \cite{LiuFG} proved finite generation
of the algebra assuming only nonnegative bisectional curvature.
With maximal volume growth, Liu \cite{LiuU} constructed $m$ functions
in the algebra giving a biholomorphism of $X$ onto $\mathbb C^m$.
Conversely, if the universal cover of $X$ does not split as a
nontrivial K\"ahler product, a single nonconstant function in the
algebra implies maximal volume growth \cite{LiuV}.

For $X$ of maximal volume growth, Liu \cite[Theorem~3]{LiuAVR}
obtained the asymptotic formula
\[
 \lim_{k\to\infty}
 \frac{\dim_{\mathbb C}\mathcal O_k(X)}
      {\dim_{\mathbb C}\mathcal O_k(\mathbb C^m)}
 =\AVR(X,h).
\]

The analogy with the K\"ahler case suggests that on a general
Riemannian manifold the existence of nonconstant harmonic functions
of polynomial growth should be closely related to the geometry at
infinity. For manifolds with nonnegative Ricci curvature and
Euclidean volume growth, Huang \cite{H23} proved the analogue of
Liu's asymptotic formula for harmonic functions under the additional
assumption that the tangent cone at infinity is unique.
A longstanding open problem in dimensions $n\geq3$ has been to
determine whether the curvature and volume assumptions alone
guarantee the existence of a nonconstant harmonic function of
polynomial growth. We study this question and two related
conjectures concerning the Poisson equation and uniformly elliptic
operators in divergence form.

\subsection{Three folklore conjectures}
In the first conjecture, the growth order $d$ may depend on the
manifold.

\resultbookmark{conj:harmonic}{Conjecture}
\begin{conjecture}\label{conj:harmonic}
If $(M^n,g)$ is connected, complete, noncompact, and without boundary,
with $\Ric_g\geq0$ and $\AVR(M,g)>0$, then
$\dim\cH_d(M,g)\geq2$ for some finite $d\geq1$.
\end{conjecture}

If the volume ratio is close to one, there is no need to assume
uniqueness. H.~Huang and X.-T.~Huang \cite{HH24} proved that for
each $\epsilon>0$ there is a $\delta=\delta(n,\epsilon)>0$ such
that $\Ric_g\geq0$ and $\AVR(M,g)\geq1-\delta$ imply the existence
of a harmonic diffeomorphism $M\to\R^n$ with components in
$\cH_{1+\epsilon}(M,g)$.

For arbitrary positive volume ratio, the analogue of the
spherical harmonic expansion involves the tangent cones at
infinity. Assume the hypotheses of Conjecture~\ref{conj:harmonic}
and let $n\geq3$. By the work of Cheeger and Colding \cite{CC,CC97},
every pointed Gromov--Hausdorff limit of $(M,R_i^{-2}g,o)$,
$R_i\to\infty$, is a metric cone $C(Y)$ with compact cross-section
$Y$. By volume convergence \cite{CC97,Colding}, the renormalized
limit measure is proportional to
$r^{n-1}\,\dd r\,\dd\mathcal H^{n-1}_Y$, with
$\mathcal H^{n-1}(Y)>0$.

On a cone with smooth cross-section, separation of variables gives
\[
 -\Delta_Y\phi=\lambda\phi,\qquad \alpha(\alpha+n-2)=\lambda
 \quad\Longrightarrow\quad
 \Delta_{C(Y)}(r^\alpha\phi)=0\quad(r>0).
\]
For a general cross-section $Y$ the same identity holds weakly for the
Laplacian associated with its metric and Hausdorff measure
\cite{Honda}. Denote the set of nonnegative degrees arising
in this way by
\[
 \mathcal D(M,g)=\bigcup_{C(Y)}
 \{\alpha\geq0:\alpha(\alpha+n-2)\in\operatorname{Spec}(-\Delta_Y)\},
\]
where the union runs over the tangent cones of $M$ at infinity.

Ding \cite{Ding} studied the problem of constructing harmonic
functions on $M$ from homogeneous harmonic functions on a
tangent cone. When the cone is unique, say $C(Y)$, Xu
\cite[Theorem~1.7]{Xu2016} proved that $\dim\cH_d(M,g)\geq2$
for every $d$ greater than the first positive degree in
$\mathcal D(M,g)$. In this case let $N_Y(t)$ count the eigenvalues
of $-\Delta_Y$ in $[0,t]$ with multiplicity. Building on earlier
estimates \cite{H19,H20}, Huang
\cite[Corollaries~1.8 and~1.9]{H23} obtained
\[
 \begin{aligned}
 \dim\cH_d(M,g)&=N_Y\bigl(d(d+n-2)\bigr)
                         &&(d>0,\ d\notin\mathcal D(M,g)),\\
 \lim_{d\to\infty}d^{1-n}\dim\cH_d(M,g)
              &=\frac{2\AVR(M,g)}{(n-1)!}.
 \end{aligned}
\]

As in Liu's formula, the ratio
$\dim\cH_d(M,g)/\dim\cH_d(\R^n,g_{\rm Euc})$ tends to $\AVR(M,g)$.

The tangent cone at infinity need not be unique
\cite{CN,Perelman}. In the general case Xu's three-circles
inequality gives the criterion \cite[Theorem~4.3]{Xu2016}
\[
 d\notin\mathcal D(M,g),\quad (0,d)\cap\mathcal D(M,g)\ne\varnothing
 \quad\Longrightarrow\quad \dim\cH_d(M,g)\geq2 .
\]
Xu \cite[Theorem~1.4 and Section~6]{Xu20} also proved existence
under a quantitative unique continuation hypothesis and on
Perelman's examples.
For the metric constructed here, $\mathcal D(\R^n,g)=\{0\}\cup
[d_0,\infty)$ for some $d_0>0$ (see \eqref{joint:ray}).
Thus no $d$ satisfies the two conditions on the left.

For the Poisson equation there is a solution common to all
these cones. The radial function $r^2/(2n)$ has Laplacian one away from
the vertex, regardless of the spectrum of the link.

\resultbookmark{conj:poisson}{Conjecture}
\begin{conjecture}\label{conj:poisson}
Under the geometric hypotheses of Conjecture~\ref{conj:harmonic},
there exist $u\in C^\infty(M)$ and finite constants $C,d\geq0$ such that
\[
 \Delta_g u=1,\qquad |u(x)|\leq C(1+d_g(o,x))^d.
\]
\end{conjecture}

Without a growth bound, solvability on a connected noncompact
manifold without boundary follows from Malgrange's surjectivity
theorem \cite[Chapter~III, Theorem~5, p.~341]{Malgrange} and unique continuation
for the Laplacian \cite{Aronszajn}. For growth estimates the
size of the source matters. The integrability condition on ball
averages in \cite[Theorem~1.1]{NST}, for instance, excludes the
constant source.

We next consider the two equations in divergence form.
For a measurable real symmetric matrix field $A$ on $\R^n$ write
$L_Au=\diver(A\nabla u)$ and assume
\begin{equation}\label{ell}
 \lambda I\leq A(x)\leq\Lambda I\quad\text{a.e. on }\R^n,
 \qquad 0<\lambda\leq\Lambda<\infty.
\end{equation}
In this setting pointwise bounds hold almost everywhere.
For locally integrable data $f,F$ and $u\in H^1_{\loc}(\R^n)$,
the equation $L_Au=f+\diver F$ means
\[
 -\int_{\R^n}A\nabla u\cdot\nabla\phi\,\dd x
 =\int_{\R^n}f\phi\,\dd x-\int_{\R^n}F\cdot\nabla\phi\,\dd x,
 \qquad \phi\in C_c^\infty(\R^n).
\]
For $d\geq0$ and $b\in\{0,1\}$ put
\[
 \mathcal P_d(A;b)=
 \{u\in H^1_{\loc}(\R^n):L_Au=b,\ |u(x)|\leq C_u(1+|x|)^d\},
 \qquad \cH_d(A)=\mathcal P_d(A;0).
\]
Whenever nonempty, $\mathcal P_d(A;1)$ is a translate of
$\cH_d(A)$. For measurable coefficients, Li
\cite[Corollary~7]{Li} proved that
$\dim\cH_d(A)\leq C(n,\lambda,\Lambda)d^{n-1}$ for $d\geq1$.
Li and Wang \cite{LW} obtained more precise bounds in terms of
the ellipticity at infinity. Lin \cite{Lin} studied
asymptotically conic operators. For growth estimates in the
presence of several possible limits, see Zhang \cite{Zhang99}
for manifolds and \cite{Zhang} for elliptic operators.
The third conjecture concerns smooth coefficients with no further
restrictions on their behavior at infinity.

\resultbookmark{conj:elliptic}{Conjecture}
\begin{conjecture}\label{conj:elliptic}
For every smooth real symmetric matrix field $A$ on $\R^n$ satisfying
\eqref{ell}, there are finite $d_0,d_1\geq0$ such that
\[
 \dim\mathcal P_{d_0}(A;0)\geq2,\qquad
 \mathcal P_{d_1}(A;1)\ne\varnothing.
\]
\end{conjecture}

\subsection{A common counterexample}
In local coordinates, a metric with matrix $G$ satisfies
\begin{equation}\label{intro:coordinate}
 L_{\sqrt{\det G}\,G^{-1}}u=\sqrt{\det G}\,\Delta_g u .
\end{equation}
Passing to divergence form preserves harmonicity. To preserve the
constant source as well, we construct global coordinates with
$\det G=1$ in which the metric remains uniformly elliptic.

\resultbookmark{thm:main}{Theorem}
\begin{theorem}\label{thm:main}
For every integer $n\geq3$ there is a smooth complete metric $g$ on
$\R^n$, Euclidean near the origin, such that for some $C\geq1$
\[
 \Ric_g\geq0,\qquad \AVR(\R^n,g)>0,\qquad
 C^{-1}g_{\rm Euc}\leq g\leq Cg_{\rm Euc}.
\]
Every $g$-harmonic function of polynomial growth is constant, and
$\Delta_g u=1$ has no solution of polynomial growth.

Moreover, there is a smooth bi-Lipschitz diffeomorphism
$F:\R^n\to\R^n$, equal to the identity near the origin, for which
$\bar g=F^*g$ has volume form $\dd y$. The matrix $A=(\bar g^{ij})$
is smooth, symmetric, uniformly elliptic and equal to $I$ near
the origin, and satisfies
\begin{equation}\label{intro:elliptic-conclusions}
 \det A=1,\qquad
 \mathcal P_d(A;0)=\spanof\{1\},\qquad
 \mathcal P_d(A;1)=\varnothing\qquad(0\leq d<\infty).
\end{equation}
In particular, Conjectures~\ref{conj:harmonic}, \ref{conj:poisson}
and~\ref{conj:elliptic} fail in every dimension $n\geq3$.
\end{theorem}

In Remark~\ref{rem:analytic} we obtain \eqref{intro:elliptic-conclusions}
for a real analytic matrix field with globally bounded derivatives
of all orders.

The spectral construction is related to a different question
of Yau \cite[Problem~48]{Yau94}, whether Euclidean space maximizes
$\dim\cH_k$ at a fixed growth order $k$. The counterexamples in
\cite{OpenAIeven,OpenAI2026} exceed the Euclidean dimension at
integer orders. In dimension three the construction of
\cite[Sections~2--6]{OpenAI2026} uses a metric depending on $k$
and keeps the average growth orders of a family of modes below
$k$. Here we must exclude nonconstant harmonic functions of every
finite growth order on a single manifold.
We therefore let the number of permuted modes tend to infinity
and estimate the inward restriction of harmonic functions on
the entire orthogonal complement of the constants.

\subsection{Periodic approximation at infinity}
For periodic $A$, the dimension of $\cH_k(A)$ equals that
of the harmonic polynomials of degree at most $k$ for every
integer $k\geq0$. Avellaneda and Lin \cite{AL} established this
result for Lipschitz coefficients, and Moser and Struwe
\cite{MS} removed the Lipschitz assumption (see also \cite{LW}).
Kuchment and Pinchover \cite{KP01,KP} related such Liouville
theorems to Floquet theory and extended them to abelian
coverings. For nonperiodic coefficients, Fischer and Otto
\cite{FO} proved higher-order Liouville theorems under
quantitative assumptions on correctors.

We allow a different periodic comparison field on each large
ball. We assume no convergence of the corresponding effective
matrices. All constant positive definite matrices give the same
set of degrees for homogeneous harmonic polynomials, although
the spaces of such polynomials depend on the matrix.

Henceforth $n\geq3$. Let $\mathcal A_{\lambda,\Lambda}$ denote the
$\mathbb Z^n$-periodic measurable symmetric fields satisfying
\eqref{ell}. We use the Frobenius norm for matrices.
Write $B_R=B_R(0)$ and
$\avint_E h\,\dd x=|E|^{-1}\int_E h\,\dd x$.
For $R>0$ define
\begin{equation}\label{varying-error}
 \beta_A(R)=\inf_{\substack{\tau>0\\ B\in\mathcal A_{\lambda,\Lambda}}}
 \left\{\frac{\tau}{R}
       +\avint_{B_R}|A(x)-B(x/\tau)|\,\dd x\right\}.
\end{equation}
Here $B(x/\tau)$ has period $\tau$ in every coordinate.
The infimum is taken separately at each radius. In particular,
$\beta_A(R)\to0$ if and only if there are periodic fields $D_R$
with the same ellipticity bounds and periods $\tau_R$ such that
\[
 \frac{\tau_R}{R}\longrightarrow0,\qquad
 \avint_{B_R}|A-D_R|\,\dd x\longrightarrow0.
\]
Neither limit requires a prescribed rate. For a fixed noninteger
growth order, even a sufficiently small fixed error will suffice.

For an integer $k\geq0$, let
\begin{equation}\label{number}
 N_k=\binom{n+k}{n}-\binom{n+k-2}{n},
\end{equation}
where $\binom{j}{n}=0$ for $j<n$. By the harmonic decomposition
of polynomials, $N_k$ is the dimension of the space of harmonic
polynomials of degree at most $k$.

\resultbookmark{orders}{Theorem}
\begin{theorem}\label{orders}
Fix a noninteger $d>0$. There exists
$\varepsilon_d=\varepsilon_d(n,\lambda,\Lambda)>0$ such that
if a measurable real symmetric field $A$ satisfies \eqref{ell} and
\begin{equation}\label{small}
 \limsup_{R\to\infty}\beta_A(R)<\varepsilon_d,
\end{equation}
then
\begin{equation}\label{dim}
 \dim\cH_d(A)=N_{\lfloor d\rfloor}.
\end{equation}
For the same $A$ and any measurable $f:\R^n\to\R$ and $F:\R^n\to\R^n$ satisfying
\begin{equation}\label{data}
 |f(x)|\leq M(1+|x|)^{d-2},\qquad
 |F(x)|\leq M(1+|x|)^{d-1}\quad\text{a.e.},
\end{equation}
there is an entire weak solution $u$ such that
\begin{equation}\label{source}
 L_Au=f+\diver F,\qquad |u(x)|\leq CM(1+|x|)^d\quad\text{a.e.},
\end{equation}
where $C$ depends only on $A,n,\lambda,\Lambda,d$. The set of
all solutions of growth at most $d$ is the affine space
$u+\cH_d(A)$ of dimension $N_{\lfloor d\rfloor}$.
\end{theorem}

\resultbookmark{vanish}{Corollary}
\begin{corollary}\label{vanish}
If \eqref{ell} holds and
\begin{equation}\label{zero}
 \beta_A(R)\longrightarrow0\qquad(R\to\infty),
\end{equation}
then all conclusions of Theorem~\ref{orders} hold at every
positive noninteger order. For each integer $k\geq0$, the spaces
$\cH_{k+\epsilon}(A)$, $0<\epsilon<1$, coincide and have
dimension $N_k$. There are fixed functions $u_1,\ldots,u_n,v$,
with $1,u_1,\ldots,u_n$ linearly independent, such that for
every $\epsilon>0$,
\begin{align}
 L_Au_i&=0,& |u_i(x)|&\leq C_{i,\epsilon}(1+|x|)^{1+\epsilon},\label{near1}\\
 L_Av&=1,& |v(x)|&\leq C_\epsilon(1+|x|)^{2+\epsilon}.\label{near2}
\end{align}
The space of all polynomial-growth $A$-harmonic
functions is infinite-dimensional.
\end{corollary}

Thus \eqref{zero} gives both conclusions of
Conjecture~\ref{conj:elliptic} even for measurable coefficients.
In particular, the result applies when $A$ tends to a constant
matrix at infinity.

\resultbookmark{constant}{Corollary}
\begin{corollary}\label{constant}
Assume \eqref{ell} and
\begin{equation}\label{convergence}
 \lim_{R\to\infty}\operatorname*{ess\,sup}_{|x|\geq R}
                     |A(x)-A_\infty|=0
\end{equation}
for some constant positive definite matrix $A_\infty$.
Then Theorem~\ref{orders} applies with $F=0$ at every noninteger
order $d>0$, and the conclusions \eqref{near1}--\eqref{near2}
hold. If $A$ and $f$ are smooth, all
these solutions are smooth.
\end{corollary}

No rate of convergence is required in \eqref{convergence}.
The growth exponents are sharp in the following sense.
Proposition~\ref{prop:endpoints} gives a single smooth field
satisfying \eqref{convergence} with $A_\infty=I$ for which
\[
 \cH_1(A)=\spanof\{1\},\qquad \mathcal P_2(A;1)=\varnothing .
\]
Thus even in Corollary~\ref{constant} one cannot in general take
$\epsilon=0$ in either \eqref{near1} or \eqref{near2}.
An algebraic rate in \eqref{convergence} suffices to recover the
integer orders (Corollary~\ref{decay}). The example in
Proposition~\ref{period:example} shows that \eqref{zero} may
require periods tending to infinity.

\subsection{Outline of the proofs}
On a metric cone the growth of a homogeneous harmonic function
is determined by an eigenvalue of the cross-section. In
our construction the index of an angular eigenvalue in the
ordered spectrum changes as we continue it along the radius. In
Section~\ref{sec:angular} we construct loops of metrics on the
sphere along which continuation through double eigenvalues
permutes the first $p-1$ nonconstant eigenlines in a single
cycle. The average degree over a cycle tends to infinity with $p$.
We traverse the loops slowly in $\log r$. In
Section~\ref{sec:transfer} we use the Dirichlet-to-Neumann
operator to separate the higher modes and adjust the metric
near the crossings so that the lower modes follow the prescribed
cycle. Inward harmonic extension then damps all mean-zero data
by an arbitrarily large power of the ratio of the radii.\looseness=-1

As long as the angular volume form is fixed, a radial solution
of $\Delta_g u=1$ of quadratic growth survives this construction.
In Section~\ref{sec:source} we vary the volume density on a
second family of annuli while preserving the radial flux.
Subtracting the radial solution leaves a source in a mode of
degree $\alpha<2$. For a fixed small amplitude and a source annulus at radius
$R$, the solution with zero outer boundary values has $L^2$ norm
at least $cR^{2-\alpha}$ on a fixed inner sphere.
In Section~\ref{sec:joint} we alternate the two types of annuli.
The decay of inward harmonic extension prevents polynomially
bounded boundary data from cancelling the contribution of the
successive sources. This proves Theorem~\ref{thm:main}.

For Theorem~\ref{orders} the relevant gap is the one between
consecutive integers. In Section~\ref{sec:positive} we use
periodic homogenization to reduce an estimate on three balls to
a constant-coefficient problem. At a noninteger order this
estimate controls growth in terms of the data and finitely many
moments on one ellipsoid. We prescribe the moments first for
operators made constant outside large balls and then pass to
the limit. Section~\ref{sec:corollaries} gives the proofs of
Corollaries~\ref{vanish} and~\ref{constant}.
Section~\ref{sec:endpoints} treats the integer orders and
the choice of periods.

\enlargethispage{11pt}
\subsection*{Acknowledgments}
Junyuan Wang would like to thank his advisor, Professor Wenshuai Jiang,
for his support and guidance over the years.
The authors are grateful to Wenshuai Jiang for suggesting that they
study these problems and for his valuable advice and guidance throughout
this work. In particular, early in the project, he suggested to us
the result now stated as Corollary~\ref{constant}. His original
arguments guided our subsequent work and ultimately led to
Theorem~\ref{orders}. We also thank Professor Gang Liu for
his valuable suggestions and for sharing his research materials with us.
We are especially grateful for his generosity and encouragement.

\section{Eigenvalue crossings on the sphere}\label{sec:angular}

We construct loops of metrics on the sphere along which the first
$p-1$ nonconstant eigenlines of the Laplacian undergo a cyclic
permutation. The estimates in Section~\ref{sec:transfer} will require
uniform geometric bounds as $p\to\infty$. Let $g_0$ be the unit
round metric on $\Sph$, $m=n-1\geq2$, and put
\[
 \sigma=\dd\Vol_{g_0},\qquad V_m=n\omega_n,\qquad \dd\mu=\sigma/V_m .
\]
We order the eigenvalues of $-\Delta_H$ with multiplicities,
starting with $\lambda_1(H)=0$. At a double eigenvalue with
distinct branch derivatives we follow the smooth branches,
allowing their order to change.

\begin{proposition}\label{angular:program}
There is a set $\cK$ of smooth metrics on $\Sph$, compact in
$C^\infty$, such that for some $\kappa,c_0,c_1>0$ and all $H\in\cK$,
\begin{equation}\label{angular:uniform}
 \dd\Vol_H=\sigma,\qquad \Ric_H\geq\kappa H,\qquad
 c_0g_0\leq H\leq c_0^{-1}g_0,\qquad
 \lambda_j(H)\geq c_1(j-1)^{2/m}.
\end{equation}
For each $p\geq3$ there is a smooth loop $H_p(s)\in\cK$ of
period $S_p$ with the following properties.
\begin{enumerate}
\item $H_p$ is constant near $s=0$ and
$\lambda_p(H_p(s))<\lambda_{p+1}(H_p(s))$ for all $s$.
\item The first $p+1$ eigenvalues are simple on $[0,S_p]$ except
at finitely many points in $(0,S_p)$. At each such point two
of the first $p$ eigenvalues coincide, their smooth branches have
distinct derivatives, and the other eigenvalues through $p+1$
are simple.
\item Continuation over one period fixes the constant eigenline
and permutes the lines $2,\ldots,p$ in a single cycle.
\item At each crossing, for the two continued unit eigenfunctions
$u,v$, there is a metric variation $H(\epsilon)$ through the
crossing metric such that
\[
 \dd\Vol_{H(\epsilon)}=\sigma,\qquad
 \left\langle u,\left.\frac{\dd}{\dd\epsilon}\right|_0
          (-\Delta_{H(\epsilon)})v\right\rangle_{L^2(\mu)}\ne0 .
\]
\end{enumerate}
The set $\cK$ contains smooth paths from $g_0$ to each $H_p(0)$
and from $H_p(0)$ to $H_{p+1}(0)$.
\end{proposition}

\subsection{Perturbation of a multiple eigenvalue}
We realize an adjacent transposition by passing through a double
eigenvalue. The perturbation argument below adapts
\cite[Section~2]{OpenAI2026} to $\Sph$ for all $m\geq2$. See
also \cite{CdV,GK,Uhlenbeck} for transversality and generic
simplicity. We normalize the volume form after constructing the
loops.

In a smooth finite-dimensional family of metrics, the spectral
projection onto an isolated cluster varies smoothly. To see this,
identify the $L^2$ spaces by multiplication by the square root
of the relative volume density. The resulting operators depend
smoothly on the parameters as maps $H^{l+2}\to H^l$ for each
integer $l\geq0$. Locally, integration of the resolvent around a
fixed contour \cite{Kato} gives the projection. Projecting a basis
at the initial metric and orthonormalizing gives a smooth frame.
Let $M$ be the matrix of $-\Delta_g$ in this $L^2(g)$-orthonormal
frame.
At a metric where $M=\lambda I$, differentiation of the Dirichlet
form in the direction $\dot g=K$ gives
\begin{equation}\label{angular:metric-variation}
 \begin{aligned}
 \dot M_{fh}&=-\int_{\Sph}\langle K,S_\lambda(f,h)\rangle\,\dd\Vol_g,\\
 S_\lambda(f,h)&=\dd f\odot\dd h
 -\tfrac12(\langle\dd f,\dd h\rangle-\lambda fh)g .
 \end{aligned}
\end{equation}
Here $f,h$ are frame elements and
$\alpha\odot\beta=(\alpha\otimes\beta+\beta\otimes\alpha)/2$.
The terms from the moving frame sum to
\[
 \lambda\int_{\Sph}(\dot f h+f\dot h)\,\dd\Vol_g
 =-\tfrac{\lambda}{2}\int_{\Sph}fh\,\tr_g K\,\dd\Vol_g
\]
by orthonormality.

\begin{lemma}\label{angular:pair-control}
Let $u_1,\ldots,u_N$ be a real orthonormal basis of the eigenspace
of $\lambda>0$ and put $v=(u_1,\ldots,u_N)^{\mathsf T}$. Then
\[
 \{\dot M(2\varphi g):\varphi\in C^\infty(\Sph)\}
 =\spanof\{v(x)v(x)^{\mathsf T}:x\in\Sph\}.
\]
If $N\geq2$, the pair $(\dot M_{11}-\dot M_{22},2\dot M_{12})$
ranges over $\R^2$ as $\varphi$ varies.
\end{lemma}

\begin{proof}
For $K=2\varphi g$, \eqref{angular:metric-variation} gives
\[
 \begin{aligned}
 \dot M_{ij}
 &=\int_{\Sph}\varphi
 \bigl((m-2)\langle\dd u_i,\dd u_j\rangle-m\lambda u_i u_j\bigr)
 \,\dd\Vol_g\\
 &=\int_{\Sph}u_i u_j
 \bigl(\tfrac{m-2}{2}\Delta_g-2\lambda\bigr)\varphi\,\dd\Vol_g .
 \end{aligned}
\]
Here we used $\Delta_g(u_i u_j)=2\langle\dd u_i,\dd u_j\rangle
-2\lambda u_i u_j$ and integrated by parts. The operator acting
on $\varphi$ is invertible on $C^\infty(\Sph)$ since
$\Delta_g\leq0$ and $\lambda>0$. Thus the two spaces of symmetric
matrices have the same orthogonal complement,
$\{Q=Q^{\mathsf T}:v^{\mathsf T}Qv\equiv0\}$.
A linear relation between the two entries would imply
\[
 a(u_1^2-u_2^2)+2bu_1u_2\equiv0 .
\]
For $(a,b)\ne(0,0)$ the quadratic form factors into two real
linear forms. One factor must vanish on an open set, contrary
to unique continuation \cite{Aronszajn}.
\end{proof}

\begin{lemma}\label{angular:internal}
Suppose the full set of indices of a positive eigenvalue
$\lambda$ is $\{a+1,\ldots,a+N\}$. For each $a<i<a+N$ there
are metrics arbitrarily close to $g$ in $C^\infty$ for which
$\lambda_i=\lambda_{i+1}$ has multiplicity exactly two.
\end{lemma}

\begin{proof}
For $N=2$ take $g$ itself. For $N>2$ put $r=i-a$.
The vectors $v(x)$ of Lemma~\ref{angular:pair-control} span $\R^N$
by linear independence of the $u_j$. Choose $N-2$ independent
ones as the columns of $V$. By Lemma~\ref{angular:pair-control}
there is a conformal factor $\varphi$ with
\[
 C=\dot M(2\varphi g)
   =V\diag(-I_{r-1},I_{N-r-1})V^{\mathsf T}.
\]
Completing the columns of $V$ to a basis shows by congruence
that $C$ has $r-1$ negative and
$N-r-1$ positive eigenvalues, and $\dim\ker C=2$.
Apply the same lemma in a basis beginning with an orthonormal
basis of $\ker C$. We can choose $\varphi_1,\varphi_2$ so that the
compressions of $E_j=\dot M(2\varphi_j g)$ to $\ker C$ have
linearly independent traceless parts.

For $g_{\epsilon,z}=e^{2\epsilon(\varphi+z_1\varphi_1+z_2\varphi_2)}g$,
choose the initial frame at $\epsilon=0$ independently of $z$. Then
\[
 D(\epsilon,z)=\frac{M(\epsilon,z)-\lambda I}{\epsilon},
 \qquad D(0,z)=C+z_1E_1+z_2E_2
\]
defines a smooth family. On the two-dimensional spectral subspace
of $D$ continuing $\ker C$, the traceless part of the matrix has
invertible $z$-derivative at $(0,0)$. Indeed, the frame derivatives
contribute zero there. By the implicit function theorem
this part vanishes along a curve $z=z(\epsilon)=O(\epsilon)$. For
small $\epsilon>0$ the remaining eigenvalues of $D$ keep their
signs and the original cluster stays isolated. The double
eigenvalue thus occupies positions
$i,i+1$.
\end{proof}

\begin{lemma}\label{angular:isolation}
Given a double eigenvalue $\lambda_i=\lambda_{i+1}$ and $K\geq i+1$,
there are arbitrarily small $C^\infty$ perturbations for which
this pair remains double and all other eigenvalues through $K$
are simple.
\end{lemma}

\begin{proof}
Write $\lambda=\lambda_i$ and choose an orthonormal pair $u,v$
spanning its eigenspace. We first show that among the variations
preserving this pair to first order, some split any other given
multiple eigenvalue. Put
\[
 \mathcal S_\lambda(u,v)=
 \begin{pmatrix}
 S_\lambda(u,u)-S_\lambda(v,v)\\ 2S_\lambda(u,v)
 \end{pmatrix},\qquad
 E=\{k:\dot M_\lambda(k)\text{ is scalar}\}.
\]
By \eqref{angular:metric-variation} and Lemma~\ref{angular:pair-control},
$E$ consists of the smooth symmetric tensors orthogonal in $L^2$
to the two independent entries of $\mathcal S_\lambda(u,v)$.

Let $\nu\ne\lambda$ be another multiple eigenvalue. If
$\dot M_\nu(k)$ were scalar for every $k\in E$, each orthonormal
pair $a,b$ of $\nu$-eigenfunctions would satisfy
\[
 \mathcal S_\nu(a,b)=T\mathcal S_\lambda(u,v),
 \qquad T\in\mathrm{GL}_2(\R).
\]
Indeed, both entries on the left lie in the real span of the two
entries on the right, by orthogonality to $E$. Their independence
by Lemma~\ref{angular:pair-control} makes the constant matrix $T$
invertible. Each nonzero traceless binary quadratic form factors
over $\R$. By symmetry and bilinearity, each row can therefore
be written $S_\nu(f,h)=S_\lambda(F,H)$ for linear combinations
of the respective pairs. By \eqref{angular:metric-variation} and
its trace, for some function $\zeta$ we have
\[
 \dd f\odot\dd h-\dd F\odot\dd H=\zeta g,\qquad
 \nu fh-\lambda FH=(m-2)\zeta .
\]
If $m\geq3$, evaluation on a nonzero vector in
$\ker\dd f\cap\ker\dd F$ gives $\zeta=0$ pointwise. If $m=2$,
the second identity suffices. Thus
\[
 \nu\begin{pmatrix}a^2-b^2\\2ab\end{pmatrix}
 =\lambda T\begin{pmatrix}u^2-v^2\\2uv\end{pmatrix}.
\]
The two columns represent $(a+ib)^2$ and $(u+iv)^2$. Now $a=0$
exactly when $(a+ib)^2$ lies on the closed negative real ray.
Its preimage under $T$ is a ray, whose preimage under complex
squaring is a line through the origin. Hence $\{a=0\}=\{w=0\}$
for some nonzero $w\in\spanof\{u,v\}$.
On a nodal domain $\Omega$ of $a$ choose signs so that $a,w>0$.
Both belong to $H^1_0(\Omega)$, since their truncations
$(a-\delta)_+,(w-\delta)_+$ have compact support in $\Omega$
and converge in $H^1(\Omega)$ as $\delta\downarrow0$. Hence
\[
 \nu\int_\Omega aw\,\dd\Vol_g
 =\int_\Omega\langle\nabla a,\nabla w\rangle\,\dd\Vol_g
 =\lambda\int_\Omega aw\,\dd\Vol_g ,
\]
a contradiction.

Enlarge $K$ if necessary so that $\lambda_K<\lambda_{K+1}$.
If another multiple eigenvalue $\nu$ occurs through $K$, choose
$k\in E$ with $\dot M_\nu(k)$ nonscalar. Apply the implicit function
theorem to the traceless part of $M_\lambda$ for
\[
 g(t,z)=g+tk+2(z_1\varphi_1+z_2\varphi_2)g,
\]
where $\varphi_1,\varphi_2$ give independent traceless parts on
the $\lambda$-eigenspace by Lemma~\ref{angular:pair-control}.
The resulting curve has $z(0)=z'(0)=0$ since $k\in E$. Along it,
$M_\lambda$ is scalar and $M_\nu=\nu I+t\dot M_\nu(k)+O(t^2)$.
Thus at least one gap opens while all strict gaps persist for
small $t$. Iteration terminates since there are only $K$ gaps
under consideration.
\end{proof}

\begin{lemma}\label{angular:simple-paths}
The metrics with simple first $K$ eigenvalues are dense in the
$C^\infty$ topology. A smooth path between two such metrics,
constant near the endpoints, admits arbitrarily small smooth
perturbations, fixed near the endpoints, for which the first $K$
eigenvalues are simple along the entire path.
\end{lemma}

\begin{proof}
Let $g(t)$, $0\leq t\leq1$, be the path and choose
$L>\max_t\lambda_K(g(t))$. By elliptic estimates, the triples
$(t,u,v)$ with $u,v$ orthonormal eigenfunctions of a common
eigenvalue at most $L$ form a compact set. A finite cover and
Lemma~\ref{angular:pair-control} give conformal factors
$\varphi_1,\ldots,\varphi_D$ whose variations span the two
traceless entries for every such pair. This persists for all
nearby paths, by the same compactness argument.

Take a smooth $\chi$ vanishing on the fixed endpoint intervals
and positive elsewhere. Set
\[
 g(t,z)=\exp\left(2\chi(t)\sum_{j=1}^D z_j\varphi_j\right)g(t),
 \qquad z\in\R^D,\quad |z|<\delta .
\]
For small $\delta$, a multiple eigenvalue starting at $i\leq K$
lies below $L$ and occurs where $\chi>0$. Fix its multiplicity
$r\geq2$. In a local frame for these $r$ eigenvalues, the map
\[
 (t,z)\longmapsto(M_{11}-M_{22},2M_{12})
\]
has rank two in $z$ at the point in question. All nearby
parameters with the same $(i,r)$ lie in its zero set, locally
a manifold of dimension $D-1$. Its projection to $\R^D$ has
measure zero. A countable cover by such neighborhoods for
each $(i,r)$ proves the assertion for almost every small $z$. Omitting $t$ and
taking $\chi=1$ proves density.
\end{proof}

\subsection{A family of metrics of revolution}

We need a path on which each gap between consecutive positive
eigenvalues closes somewhere. A path of metrics of revolution
will also supply the cross-section in Section~\ref{sec:source}.

Write points of $\Sph$ away from the poles as
$(\sqrt z\,\omega,x)$, where $-1<x<1$, $z=1-x^2$ and
$\omega\in\mathbb S^{m-1}$. For $0<u\leq1$ set
\begin{equation}\label{angular:revolution}
 B_u=uz+(1-u)\frac{u^2z}{u^2+z},\qquad
 G_u=\frac{\dd x^2}{B_u}+B_u\,g_{\mathbb S^{m-1}} .
\end{equation}

\begin{lemma}\label{angular:boundaries}
The metrics $G_u$ are smooth on $\Sph$, $G_1=g_0$, and
$\operatorname{Sec}_{G_u}\geq u$. There exists $u_0\in(0,1)$
such that for every $i\geq2$,
$\lambda_i(G_u)=\lambda_{i+1}(G_u)$ for some $u\in[u_0,1]$.
\end{lemma}

\begin{proof}
Write $B=B_u$ and let primes denote $x$-derivatives.
Since $B(\pm1)=0$ and $B'(\pm1)=\mp2$, near either pole
$B=y^2 b(y^2)$ for $y=\sqrt{2(1-|x|)}$ and a smooth function
$b$ with $b(0)=1$. The meridian distance from the pole is
$\int_0^y b(v^2)^{-1/2}\,\dd v$. In this distance coordinate
$\sqrt B$ extends as a smooth odd function with derivative one
at zero. This proves smoothness at the poles, also in the parameter
$u>0$. The meridian sectional curvature is
\[
 -\frac{B''}{2}
 =u+(1-u)\left(\frac{u^4}{(u^2+z)^2}
                 +\frac{4x^2u^4}{(u^2+z)^3}\right)\geq u .
\]
On $[0,1]$ we have $B'\leq0$, so
$((B')^2+4uB)'=2B'(B''+2u)\geq0$. The endpoint values and
symmetry give $(B')^2+4uB\leq4$ on $[-1,1]$. Thus the tangential
sectional curvature, when present, is $(1-(B')^2/4)/B\geq u$
away from the poles. These are the eigenvalues of the curvature
operator, and the bound extends to the poles by continuity.

The round eigenvalue of degree $l$ and its last index are
\begin{equation}\label{angular:round-counting}
 L_l=l(l+m-1),\qquad b_l=\binom{l+m}{m}+\binom{l+m-1}{m}.
\end{equation}
The gaps inside each degree are closed at $u=1$. Fix $i=b_l$,
$l\geq1$, put $\theta=(m-2)/2$ and choose $0<u_0<1$ with
$36(8/3)^\theta\pi^2u_0^2<1$. Since
\[
 -\Delta_{G_u}=-B^{-\theta}\partial_x(B^{\theta+1}\partial_x)
                     +B^{-1}(-\Delta_{\mathbb S^{m-1}}),
\]
the subspace $E_j$ of functions of spherical harmonic degree $j$
on almost every latitude reduces $-\Delta_{G_u}$. Indeed, the
operator $\Delta_{\mathbb S^{m-1}}$ is the sum of squares of the rotation fields
in the first $m$ coordinates. These fields are smooth even at the
poles and preserve each eigenspace of $-\Delta_{G_u}$, so we can
diagonalize the angular Laplacian on each such eigenspace.
Denote the eigenvalues of $-\Delta_{G_u}$ on $E_j$, starting
with index one, by $\mu_k^{(j)}(u)$.
They belong to the full spectrum and vary continuously for $u>0$
by the min--max principle on the fixed subspace $E_j\cap H^1(\Sph)$.

Suppose the gap at $i$ stays open on $[u_0,1]$ and let
$\lambda_{\rm mid}(u)=(\lambda_i(G_u)+\lambda_{i+1}(G_u))/2$. At $u=1$
there is one zonal harmonic of each degree, and
$z^{l/2}Y_l(\omega)$ is a round harmonic of degree $l$ for each
spherical harmonic $Y_l$ of degree $l$ on $\mathbb S^{m-1}$.
Thus
\[
 \mu_1^{(l)}(1)\leq L_l<\lambda_{\rm mid}(1)<L_{l+1}=\mu_{l+2}^{(0)}(1).
\]
Neither eigenvalue can pass through $\lambda_{\rm mid}(u)$ while the gap
is open. Hence $\mu_1^{(l)}(u)<\mu_{l+2}^{(0)}(u)$ throughout
$[u_0,1]$.

By \eqref{angular:revolution}, $uz\leq B\leq uz+u^2\leq2u$.
The angular energy alone gives
$\mu_1^{(l)}(u)\geq l(l+m-2)/(2u)$. For the zonal functions
use the first $l+2$ Dirichlet eigenfunctions of
$I=[-1/2,1/2]$, extended by zero. On $I$, $3u/4\leq B\leq2u$.
The min--max principle applied to the quotient
$\int_I B^{\theta+1}|v'|^2\,\dd x/\int_I B^\theta |v|^2\,\dd x$
gives
\[
 \frac{l^2}{2u}\leq\mu_1^{(l)}(u)<\mu_{l+2}^{(0)}(u)
 \leq 2u(8/3)^\theta\pi^2(l+2)^2
 \leq18u(8/3)^\theta\pi^2l^2 .
\]
At $u=u_0$ this contradicts the choice of $u_0$, independently
of $l$.
\end{proof}

\subsection{Construction of the loops}

\begin{proof}[Proof of Proposition~\ref{angular:program}]
Fix $p\geq3$ and put $\mathcal C=\{G_u:u_0\leq u\leq1\}$.
For $2\leq i<p$ choose $G_{u_i}$ by Lemma~\ref{angular:boundaries}.
By Lemmas~\ref{angular:internal} and~\ref{angular:isolation},
arbitrarily close to $G_{u_i}$ there is a metric whose first
$p+1$ eigenvalues are simple except for a double eigenvalue at
$i,i+1$. Lemma~\ref{angular:pair-control} and the inverse function
theorem give a two-parameter family through this metric in which
the matrix on the corresponding spectral subspace is
\[
 M(s,z)=b(s,z)I+\begin{pmatrix}s&z\\z&-s\end{pmatrix}
\]
in a smooth orthonormal frame. Along $z=0$, $-\eta\leq s\leq\eta$,
the branches $b(s,0)\pm s$ exchange order, while
$\partial_z M_{12}(0,0)=1$. Take $\eta$ so small that all other
gaps through $p+1$ stay open.

Choose a base metric near $g_0$ with its first $p+1$ eigenvalues
simple. Join it to each end of the $i$th arc by following
$G_u$ from $G_1$ to $G_{u_i}$ with short interpolations at the
ends. Reparametrize the joining paths to be constant near their
endpoints and apply Lemma~\ref{angular:simple-paths} with $K=p+1$.
Traversing each arc and returning to the base metric gives the
successive transpositions
\[
 (2,3),\ (3,4),\ \ldots,\ (p-1,p),
\]
whose product is a single cycle. Parametrize each arc with
positive speed at the crossing and zero speed near its ends.

All perturbations can be taken small enough to preserve positive
Ricci curvature and keep the loop within $1/p$ of $\mathcal C$
in $C^p$. Include short paths from $g_0$ to the base metrics
and between consecutive base metrics with the same bounds.
The closure of their union with the loops and $\mathcal C$ is
compact in $C^\infty$. Indeed, any sequence with $p\to\infty$
has a subsequence converging to an element of $\mathcal C$.

For the volume normalization use Moser's construction \cite{Moser}.
Given a metric $h$, set
\[
 c(h)=\bigl(V_m/\Vol(\Sph,h)\bigr)^{2/m},\qquad
 \dd\Vol_{c(h)h}=\rho\sigma,\qquad \rho_\tau=1+\tau(\rho-1).
\]
Let $\Phi_\tau$ be the flow, starting at the identity, of
$X_\tau=\rho_\tau^{-1}\nabla_0\phi$, where
$\Delta_0\phi=1-\rho$ and $\int_{\Sph}\phi\,\dd\mu=0$. Then
\[
 \frac{\dd}{\dd\tau}\Phi_\tau^*(\rho_\tau\sigma)
 =\Phi_\tau^*\bigl((\rho-1+\diver_0(\rho_\tau X_\tau))\sigma\bigr)=0.
\]
Thus $\mathcal G(h)=\Phi_1^*(c(h)h)$ has volume form $\sigma$.
The map $\mathcal G$ fixes $g_0$, is continuous in $C^\infty$
and depends smoothly on smooth parameters. If $v$ belongs to
our orthonormal frame in $L^2(h)$, its counterpart in $L^2(\mu)$
is $V_m^{1/2}c(h)^{-m/4}\Phi_1^*v$. In this frame the matrix
is $c(h)^{-1}M(s,z)$. At the double
eigenvalue the derivative of the scalar factor contributes only
a scalar matrix and the frame derivatives cancel by orthonormality
in the fixed measure. Thus the difference of the slopes and
the off-diagonal derivative both remain nonzero.

Take $\cK$ and $H_p$ to be the images of the compact set and
the loops under $\mathcal G$. Compactness and positivity of
Ricci curvature give the geometric bounds in \eqref{angular:uniform}.
Since the measure is fixed, min--max gives
$\lambda_j(H)\geq c_0\lambda_j(g_0)$. Now apply
\eqref{angular:round-counting}.
\end{proof}

We use the fixed spaces
\[
 \mathscr H=L^2(\Sph,\mu),\qquad \mathscr H_0=\{1\}^{\perp}
\]
with norm $\|\cdot\|_2$. Along $H_p$ we write
$\lambda_i(s),e_i(s)$ for the smoothly continued eigenvalues
and real unit eigenfunctions, $1\leq i\leq p$, and
$\lambda_i^{\rm ord}(s)$ for the ordered eigenvalues.
At each crossing the two frame elements along $z=0$ give a
smooth continuation of the eigenfunctions.
After $(p-1)S_p$ each line returns to itself, so the normalized
eigenfunctions are periodic with period $2(p-1)S_p$. In particular,
all their derivatives are bounded for fixed $p$.
For $x\geq0$ we denote the corresponding homogeneity by $d_n(x)$, so
\[
 d_n(x)=\sqrt{(n-2)^2/4+x}-(n-2)/2,\qquad
 d_n(x)(d_n(x)+n-2)=x .
\]

\section{Harmonic restriction across a slowly varying annulus}\label{sec:transfer}

For any $q>0$ we use the loops of Proposition~\ref{angular:program}
to construct an annulus $R^{1/2}<r<R$ on which inward harmonic
restriction on mean-zero data has norm at most $R^{-q}$. Write
$\Omega_R=\{|x|<R\}$ and identify $\partial\Omega_R$ with $\Sph$.
For $0<r<R$ and $v\in C^\infty(\Sph)$ let $\cR_{r,R}v$ be the
trace on $\partial\Omega_r$ of the harmonic extension of $v$ to
$\Omega_R$. We use $\|\cdot\|$ for operator norms.

We allow $\cK$ in \eqref{angular:uniform} to be enlarged by a compact
family of metrics of positive Ricci curvature with volume form $\sigma$,
adjusting the constants accordingly. Fix
\begin{equation}\label{geom:slope-range}
 0<a_-<b_+<\min\{1,\sqrt{\kappa/(m-1)}\}.
\end{equation}

\begin{proposition}\label{transfer:annular}
Let $g$ be a smooth metric with $\Ric_g\geq0$ on a closed ball
centered at the origin. Suppose every harmonic function on a
concentric subball has constant spherical mean with respect to
$\mu$. In a collar of the boundary assume
$g=\dd r^2+f(r)^2H_{\rm in}$, where $H_{\rm in}$ is joined to $g_0$
by a smooth path in $\cK$ and
\[
 f''=0,\qquad f'>a_-,\qquad f/r\leq b_+ .
\]
Assume also that $f$ extends inwards to an increasing concave
function with $f(0)=0$. Given $q,\epsilon>0$, for arbitrarily
large integers $J$ one can extend $g$ smoothly past radius $e^N$,
$N=2J$, in the form
\[
 g=\dd r^2+f(r)^2H(t),\qquad t=\log r,\qquad \dd\Vol_{H(t)}=\sigma,
\]
such that $\Ric_g\geq0$, $f''\leq0$, $f'>a_-$, the decrease in $f'$
is less than $\epsilon$, and
\begin{equation}\label{match:chosen-annulus}
 \|\cR_{e^J,e^N}\|_{\mathscr H_0\to\mathscr H_0}\leq e^{-qN}.
\end{equation}
The metric $H$ is stationary near $J$ and $N$. Both $H$ and $f'$
are constant on collars immediately before $J-1$ and after $N+1$,
and on a final collar where $H=H_{\rm in}$. Throughout the extension
we may require $\|H_t\|_{C^0}<\epsilon$ and keep $H$ in any prescribed
$C^\infty$ neighborhood of $\cK$.
\end{proposition}

We adapt the matching argument of \cite[Sections~5--6]{OpenAI2026}
to the Dirichlet-to-Neumann operator in logarithmic radius.
On a cone the eigenvalues of this operator are the nonnegative
degrees of homogeneous harmonic functions. We first estimate the
error in this description for slowly varying angular metrics. At
each crossing we then adjust the metric so that the low modes
follow the continued eigenlines through a full cycle.

\subsection{Curvature and the choice of scales}
With primes denoting $r$-derivatives, put
\[
 b=f/r,\qquad Q=rf'/f,\qquad B=\tfrac12 H^{-1}H_t,\qquad k=-rf''.
\]
The shape operator of a sphere is $S=r^{-1}(QI+B)$, with
$\tr B=0$ and $Q_t=Q-Q^2-k/b$. In a radially parallel orthonormal
frame the Ricci tensor has blocks
\begin{align*}
 r^2\Ric_{rr}&=mk/b-\tr(B^2),\\
 r^2\Ric_{rT}&=b^{-1}\diver_H B,\\
 r^2\Ric_T&=b^{-2}\Ric_H-\bigl((m-1)Q^2-k/b\bigr)I
                      +(1-mQ)B-B_t .
\end{align*}
Indeed, the Gauss and Codazzi equations give the unscaled blocks
$-\partial_r\tr S-\tr(S^2)$, $\diver S-\dd\tr S$ and
$f^{-2}\Ric_H-\partial_r S-(\tr S)S$, with one index raised in the
last block. If $E$ is an $H$-orthonormal frame with $E_t=-BE$,
then $f^{-1}E$ is radially parallel. Moreover,
$(E^{-1}BE)_t=E^{-1}B_tE$.

As long as $f'>a_-$ and $k\geq0$, concavity gives
$a_-<f'\leq b\leq b_+$ and $0<Q\leq1$.
Fix $0<2\tau<\kappa/b_+^2-(m-1)$. For $H$ sufficiently close to
$\cK$ in $C^2$ and $|B|+|B_t|$ sufficiently small,
$r^2\Ric_T\geq\tau I$. The Schur complement then gives
$\Ric_g\geq0$ provided
\begin{equation}\label{geom:criterion}
 k\geq\frac{b_+}{m}
      \left(\tr(B^2)+\frac{|\diver_H B|_H^2}{\tau a_-^2}\right).
\end{equation}
We prescribe $k(t)$ and solve $f''(r)=-k(\log r)/r$ from the
incoming collar. The decrease in $f'$ is $\int k\,\dd t$.

\begin{lemma}\label{geom:realization}
Any smooth path in $\cK$ starting at $H_{\rm in}$ and constant
near its endpoints can be realized as $H(t)$ on an extension
with $\Ric_g\geq0$, $f''\leq0$ and $f''=0$ on the outgoing collar.
Both $\|H_t\|_{C^0}$ and the decrease in $f'$ can be made
arbitrarily small.
\end{lemma}

\begin{proof}
For a path $\Gamma$ on $[0,1]$ put $s=(t-T)/D$ and set
$H(t)=\Gamma(s)$, $k(t)=G D^{-2}\chi(s)$ on $[T,T+D]$.
Here $\chi\geq0$ is smooth, compactly supported in $(0,1)$ and
equal to one on the support of $\Gamma'$. Since
\[
 |B|+|\diver_H B|=O(D^{-1}),\qquad |B_t|=O(D^{-2}),
 \qquad \int k\,\dd t=\frac{G}{D}\int_0^1\chi(s)\,\dd s,
\]
we can first choose $G$ for \eqref{geom:criterion} and then take
$D$ large enough to keep $f'>a_-$ and satisfy the prescribed
bounds.
\end{proof}

Fix an integer $p\geq3$. Use the lemma to join $H_{\rm in}$ to $H_p(0)$ via
$g_0$, with paths stationary at their ends. Keep this extension
fixed as $J\to\infty$. Continue with $f$ affine and $H=H_p(0)$
up to $t=J-1$. Set
\begin{equation}\label{geom:scales}
 P_*=(p-1)S_p,\qquad h=P_*/J,\qquad
 s(t)=h(t-J),\qquad \delta=h^{3/4}.
\end{equation}
The phase $s$ runs from $0$ to $P_*$ on $[J,N]$, so each
eigenline completes one cycle. In Lemma~\ref{match:lines} we
will use $\delta=o(\sqrt h)$ to obtain a contraction and
$h=o(\delta)$ to match the solutions across the crossings.
The constants
$C_p,c_p>0$ below may vary from line to line and depend on the
fixed paths, the loop and \eqref{geom:slope-range}. They are
independent of $J$ and of the parameters $z_\nu$ introduced next.

Choose disjoint intervals about the crossing phases $s_\nu$ in
$(0,P_*)$ and smooth cutoffs $\chi_\nu$ supported there and equal
to one near $s_\nu$. On the corresponding intervals take
\[
 H(t)=H_p(s)\exp\bigl(z_\nu\delta\,\chi_\nu(s)K_\nu(s)\bigr),
 \qquad -1\leq z_\nu\leq1 ,
\]
and elsewhere take $H(t)=H_p(s)$. At $s_\nu$ the endomorphism
$K_\nu$ is the variation in Proposition~\ref{angular:program}
with one index raised. Extend it smoothly, taking the trace-free
self-adjoint part relative to $H_p(s)$. This preserves its value
at $s_\nu$ and gives $\dd\Vol_{H(t)}=\sigma$. In every fixed
spatial $C^l$ norm we have
\begin{equation}\label{geom:angular-speed}
 H-H_p(s)=O_p(\delta),\qquad
 \partial_t^aH=O_p(h^a)\quad(a\geq1),
\end{equation}
with constants also depending on $l,a$.

Extend $H$ by $H_p(0)$ just before $J$ and after $N$. Take
$k=G_ph^2$ on $[J,N]$, cutting it off smoothly on the adjacent
unit intervals where $H$ is stationary. By \eqref{geom:angular-speed}
a single $G_p$ suffices for \eqref{geom:criterion} for the entire
parameter cube. Thus $k$ and $f$ can be fixed independently of $z$.
The decrease in $f'$ is at most $G_ph^2(J+2)=O_p(h)$. We also have
\begin{equation}\label{geom:radial-tail}
 |b_t|=O_p(h^2)\qquad (J/2\leq t\leq N).
\end{equation}
Indeed, for large $J$ the initial connecting path ends before
$J/2$. On the affine part $b_t=O_p(e^{-t})$, and thereafter
$b_{tt}+b_t=-k$.

\subsection{The Dirichlet-to-Neumann operator}
Angular integration of the harmonic equation gives
$(f^m\bar u')'=0$ on the extension, where
$\bar u(r)=\int_{\Sph}u(r,\omega)\,\dd\mu$. The flux vanishes
at the incoming collar by hypothesis, so the mean remains constant.
Whenever harmonic extensions preserve this mean, the maximum
principle gives $|\cR_{r,R}v|^2\leq\cR_{r,R}(|v|^2)$ for smooth
$v$. Integration, density and Dirichlet uniqueness yield
\begin{equation}\label{transfer:composition}
 \|\cR_{r,R}\|_{\mathscr H\to\mathscr H}\leq1,\qquad
 \cR_{r,R}\cR_{R,S}=\cR_{r,S}\quad(0<r<R<S).
\end{equation}

Write $\gamma=n-2$. In logarithmic radius the harmonic equation is
\[
 u_{tt}+(\gamma+mb_t/b)u_t-C(t)u=0,\qquad C(t)=b^{-2}(-\Delta_{H(t)}).
\]
For $v\in C^\infty(\Sph)$ set
$\mathcal S(t)v=e^t(\partial_r u)|_{r=e^t}$, where $u$ is the harmonic
extension of $v$ to $\Omega_{e^t}$. Here and below we also write
$u(t)$ for the trace at $r=e^t$. Along a smooth harmonic function
we have $u_t=\mathcal S(t)u$. By Green's identity $\mathcal S(t)$
is symmetric in $\mathscr H$ and
\[
 \langle\mathcal S(t)v,v\rangle
 =\frac{e^t}{V_m f(e^t)^m}
    \min_{U|_{\partial\Omega_{e^t}}=v}
       \int_{\Omega_{e^t}}|\nabla_g U|^2\,\dd\Vol_g .
\]

\begin{lemma}\label{transfer:dtn}
For $J\leq t\leq N$ set $D(t)=d_n(C(t))$ by spectral calculus.
The difference $\mathcal S(t)-D(t)$ extends to a bounded
self-adjoint operator on $\mathscr H$, with
\begin{equation}\label{transfer:instantaneous-dtn}
 \|\mathcal S(t)-D(t)\|\leq C_p h .
\end{equation}
\end{lemma}

\begin{proof}
Set $\ell=J/2$. In the variable $x=\log r-t$ the normalized
energy on $[-\ell,0]$ is
\[
 \int_{-\ell}^0 w(x)\bigl(\|U_x\|_2^2+
       \langle C(t+x)U,U\rangle\bigr)\,\dd x,\qquad
 w(x)=e^{-x}\left(\frac{f(e^{t+x})}{f(e^t)}\right)^m .
\]
Primes in this proof denote $x$-derivatives. Since $t-\ell\geq J/2$,
estimates \eqref{geom:angular-speed} and \eqref{geom:radial-tail}
give, for $\varepsilon=C_ph$,
\[
 |w'/w-\gamma|\leq\varepsilon,\qquad
 |\partial_x\langle C(t+x)\phi,\phi\rangle|
     \leq\varepsilon\langle C(t+x)\phi,\phi\rangle .
\]
The second bound follows by differentiating
$b^{-2}\int_{\Sph}|\dd\phi|_H^2\,\dd\mu$ for fixed $\phi\in H^1(\Sph)$.
Integrating the inequalities up to $x=0$ and using $w(0)=1$,
we obtain lower and upper bounds for the energy by replacing its
integrand with
\[
 e^{\beta x}\bigl(\|U_x\|_2^2+\langle C(t)U,U\rangle\bigr),
 \qquad
 \beta=\begin{cases}
 \gamma+2\varepsilon&\text{for the lower bound},\\
 \gamma-2\varepsilon&\text{for the upper bound}.
 \end{cases}
\]
For the lower bound on $\langle\mathcal S(t)v,v\rangle$ we
discard the inner ball and leave $U(-\ell)$ free. For the upper
bound we require $U(-\ell)=0$ and extend by zero. In both cases
$U(0)=v$.

Expand in an orthonormal eigenbasis of $C(t)$. For an eigenvalue
$\xi$ let $d$ be the nonnegative root of $d(d+\beta)=\xi$ and set
$\omega=2d+\beta$. The scalar minimizer with outer value one
solves $(e^{\beta x}u')'=\xi e^{\beta x}u$ and is given by
\[
 u(x)=\frac{e^{dx}+a e^{-(d+\beta)x}}{1+a},
 \qquad
 a=\begin{cases}
 \dfrac{d}{d+\beta}e^{-\omega\ell}&\text{if }u'(-\ell)=0,\\
 -e^{-\omega\ell}&\text{if }u(-\ell)=0 .
 \end{cases}
\]
Integration by parts gives its energy as
$u'(0)=d-\omega a/(1+a)$. Since $\gamma\geq1$, for large $J$
we have $\omega\geq\beta\geq1/2$. Using
$|\partial_\beta d|=d/(2d+\beta)\leq1/2$, we get uniformly in $\xi$
\[
 |u'(0)-d_n(\xi)|
 \leq\frac{\omega}{e^{\omega\ell}-1}+\frac{|\beta-\gamma|}{2}
 \leq\frac{1/2}{e^{J/4}-1}+\varepsilon\leq C_ph .
\]
Summing the scalar energies gives
$|\langle(\mathcal S(t)-D(t))v,v\rangle|\leq C_ph\|v\|_2^2$.
Indeed, for smooth $v$ the sum converges since $d_n(\xi)\leq\sqrt\xi$.
The energy bound controls the derivatives of the partial sums,
and the prescribed outer trace controls the constant mode. Thus
the series of minimizers converges in $H^1$ on the finite cylinder.
Polarization and density prove \eqref{transfer:instantaneous-dtn}.
\end{proof}

\subsection{Separation of the higher modes}
We work in $\mathscr H_0$ with smooth boundary data. Our aim is
to separate a finite-dimensional space of harmonic traces from a
remainder that decays faster towards the interior.
The columns of $\Phi(t)\colon\R^{p-1}\to\mathscr H_0$ are the
continued eigenfunctions $e_i(s(t))$, $2\leq i\leq p$, of the
unperturbed family. Write a dot for $\partial_t$. Then
$\Phi^*\Phi=I$, $\|\dot\Phi\|=O_p(h)$ and
\[
 C_0=b^{-2}(-\Delta_{H_p(s)}),\quad
 d_i=d_n(b^{-2}\lambda_i(s)),\quad
 D_0=\diag(d_2,\ldots,d_p),\quad d_*=\max_{2\leq i\leq p}d_i .
\]
For some $\eta_p>0$ and all sufficiently large $J$,
\begin{equation}\label{transfer:high-gap}
 \|\mathcal S\Phi-\Phi D_0\|\leq C_p\delta,\qquad
 \langle\mathcal S x,x\rangle\geq(d_*+3\eta_p)\|x\|_2^2
       \quad(x\perp\operatorname{ran}\Phi).
\end{equation}
In fact, $D(D+\gamma)=C$ and \eqref{geom:angular-speed} give
\begin{equation}\label{transfer:residual}
 R_i:=(D-d_i)e_i=(D+d_i+\gamma)^{-1}(C-C_0)e_i,\qquad
 \|R_i\|_2\leq C_p\delta .
\end{equation}
Here $\|(C-C_0)e_i\|_2=O_p(\delta)$ by the uniform $C^2$
bounds on the $e_i$ for fixed $p$, and
$\|(D+d_i+\gamma)^{-1}\|\leq1/\gamma$. Lemma~\ref{transfer:dtn}
now gives the first estimate.

For the second estimate, $C(t)\geq(1-C_p\delta)C_0(t)$ as forms.
In the lower comparison integral of Lemma~\ref{transfer:dtn}
we can therefore use $(1-C_p\delta)C_0(t)$ in place of $C(t)$.
Expanding in the reference eigenbasis, the coefficients of the
outer trace $x$ through index $p$ vanish. The scalar lower bound
then gives
\[
 \langle\mathcal S x,x\rangle
 \geq \bigl(d_n((1-C_p\delta)b^{-2}
                 \lambda_{p+1}^{\rm ord}(s))-C_ph\bigr)\|x\|_2^2 .
\]
The minimum of
$d_n(b^{-2}\lambda_{p+1}^{\rm ord}(s))-d_*$ over $[0,P_*]\times
[a_-,b_+]$ is positive by Proposition~\ref{angular:program}.
Taking $4\eta_p$ equal to this minimum proves \eqref{transfer:high-gap}.

For a harmonic trace $u$ put $y=\Phi^*u$ and $x=u-\Phi y$.
Define
\[
 M_0=(\dot\Phi^*+\Phi^*\mathcal S)\Phi,\qquad
 B_1=(\dot\Phi^*+\Phi^*\mathcal S)(I-\Phi\Phi^*).
\]
Differentiation gives
\begin{align}
 \dot y&=M_0y+B_1x,\qquad
 \|M_0-D_0\|+\|B_1\|\leq C_p\delta,\label{transfer:low}\\
 \tfrac12\partial_t\|x\|_2^2
 &=\langle\mathcal S x,x\rangle+
       \langle x,(\mathcal S\Phi-\dot\Phi)y\rangle .
 \label{transfer:high}
\end{align}
The bound in \eqref{transfer:low} follows from
\eqref{transfer:high-gap} and the symmetry of $\mathcal S$, which
gives $B_1^*=(I-\Phi\Phi^*)(\dot\Phi+\mathcal S\Phi)$ and hence
a bounded extension of $B_1$ to $\mathscr H_0$.

Take boundary data in $\operatorname{ran}\Phi(N)$ and let
$U(t)=\cR_{e^t,e^N}\Phi(N)$ for $t<N$, $U(N)=\Phi(N)$.
We claim that $Y=\Phi^*U$ is invertible and
\begin{equation}\label{transfer:backward-graph}
 Z=UY^{-1}=\Phi+V,\qquad \Phi^*V=0,\qquad \|V\|\leq C_p\delta .
\end{equation}
Indeed, for $u=U(t)v$, $v\ne0$, we have $x(N)=0$ and $y(N)=v$.
Take $r_0=K_p\delta$ with $K_p$ large. At any point where
$\|x\|_2=r_0|y|>0$, \eqref{transfer:high-gap}--\eqref{transfer:high}
give
\[
 \tfrac12\partial_t(\|x\|_2^2-r_0^2|y|^2)
 \geq r_0\bigl(3\eta_p r_0-C_p\delta(1+r_0+r_0^2)\bigr)|y|^2>0 .
\]
This excludes a first contact as $t$ decreases from $N$.
A simultaneous zero is also impossible. Up to the first contact,
$\|x\|_2\leq r_0|y|$ gives $|\dot y|\leq C_p|y|$, whence
$|y(t)|\geq e^{-C_p(N-t)}|v|$. Thus $Yv\ne0$, and
$\|(U-\Phi Y)v\|_2\leq r_0|Yv|$ proves \eqref{transfer:backward-graph}.

Set $M=M_0+B_1V$. Since $\dot U=\mathcal S U$ and $U=ZY$,
\eqref{transfer:low} gives
\[
 \dot Y=MY,\qquad
 \dot Z=\mathcal S Z-ZM .
\]
For any harmonic trace of mean zero the remainder $w=u-Zy$
is orthogonal to $\operatorname{ran}\Phi$. The equations become
\begin{equation}\label{transfer:triangular}
 \dot y=My+B_1w,\qquad \dot w=\mathcal S w-ZB_1w .
\end{equation}
Since $\|ZB_1\|\leq C_p\delta$, \eqref{transfer:high-gap} gives
$\tfrac12\partial_t\|w\|_2^2\geq(d_*+2\eta_p)\|w\|_2^2$, whence
\begin{equation}\label{transfer:tail}
 \|w(t)\|_2\leq
 \exp\left(-\int_t^N(d_*(v)+2\eta_p)\,\dd v\right)\|w(N)\|_2 .
\end{equation}

For fixed $J$, $M$ depends continuously on $z=(z_\nu)_\nu$
in the uniform norm. Indeed, on $\overline{\Omega}_{e^N}$ the
coefficients vary continuously in every $C^l$ norm and the data
$\Phi(N)$ are fixed. The maximum principle and the global Schauder
estimate \cite[Theorem~6.6]{GT} give uniform $C^{2,\alpha}$ bounds
for the extensions defining $U$, for any fixed $0<\alpha<1$.
Compactness and uniqueness give continuity in $C^1$, and the
assertion follows from $M=\dot Y Y^{-1}$. This use of the
Schauder estimate requires no uniformity as $J\to\infty$.

\subsection{Matching at the crossings}
On the space of traces in \eqref{transfer:backward-graph} the
equation is $\dot y=My$. At a crossing $s_\nu$ of the lines
$j,i$ we control their coupling by varying $z_\nu$.
By symmetry of $D$, \eqref{transfer:residual} gives the exact identity
\[
 (d_j+d_i+\gamma)\langle e_j,R_i\rangle
   =\langle e_j,(C-C_0)e_i\rangle-\langle R_j,R_i\rangle .
\]
Write $\mathcal L_\theta$ for the nonnegative Laplacian of
$H_p(s)\exp(\theta K_\nu(s))$. Where $\chi_\nu=1$,
\begin{equation}\label{transfer:crossing-entry}
 M_{ji}=z_\nu\delta\,m_{ji}(s,b)+O_p(h+\delta^2),\qquad
 m_{ji}=
 \frac{b^{-2}\langle e_j,(\partial_\theta\mathcal L_\theta)_{\theta=0}e_i\rangle}
      {d_j+d_i+\gamma}.
\end{equation}
Indeed,
$M=\Phi^*D\Phi+O_p(h+\delta^2)$ by
\eqref{transfer:instantaneous-dtn}, \eqref{transfer:low} and
\eqref{transfer:backward-graph}. Taylor expansion of
$\mathcal L_\theta e_i$ at $\theta=0$ now gives
\eqref{transfer:crossing-entry}. By Proposition~\ref{angular:program}
we may choose the sign of $K_\nu$ and shrink the interval so that
$m_{ji}=m_{ij}\geq c_p>0$ throughout it for all $a_-\leq b\leq b_+$.
The equality holds because $\mathcal L_\theta$ is symmetric
for the fixed measure $\mu$.

\begin{lemma}\label{match:lines}
For all sufficiently large $J$ there exist parameters
$z_\nu=O_p(h^{1/4})$, an invertible $C^1$ matrix $W(t)$ and
continuous functions $\sigma_i(t)$, $2\leq i\leq p$, such that
\begin{equation}\label{match:invariance}
 \dot W=MW-W\diag(\sigma_i),\qquad
 W=I+O_p(\sqrt h),\qquad \sigma_i=d_i+O_p(h).
\end{equation}
\end{lemma}

\begin{proof}
Write $M=D_0+E$ and normalize each column $v_i$ of $W$ by
$(v_i)_i=1$. Denote the remaining entries by $\xi_{ji}$, $j\ne i$.
Then $\sigma_i=(Mv_i)_i$ and
\begin{equation}\label{match:recurrence}
 \dot \xi_{ji}=\vartheta_{ji}\xi_{ji}+F_{ji},\qquad
 \vartheta_{ji}=d_j-d_i,\qquad F_{ji}=(Ev_i)_j-\xi_{ji}(Ev_i)_i .
\end{equation}
Since $E=O_p(\delta)$, on the unit cube $\max_{j\ne i}|\xi_{ji}|\leq1$
we have $|F|+\operatorname{Lip}_\xi F\leq C_p\delta$.

We first solve for every $z$ in the parameter cube, allowing
jumps at the crossings. For each ordered pair we suppress the
indices and cut $[J,N]$ at the zeros of $\vartheta$.
On each resulting interval $(\alpha,\beta)$ solve the scalar equation
from the end at which the exponential decays towards the interior,
\begin{equation}\label{match:values}
 (\mathcal G F)(t)=
 \int_{t_0}^t \exp\left(\int_v^t \vartheta(\tau)\,\dd\tau\right) F(v)\,\dd v,
 \qquad
 t_0=\begin{cases}
 \alpha& \vartheta<0,\\
 \beta& \vartheta>0 .
 \end{cases}
\end{equation}
At a change from positive to negative both traces are zero.
At a change from negative to positive they may differ. Since
$\vartheta_{ij}=-\vartheta_{ji}$, each crossing gives one matching condition.

The zeros of $\lambda_j-\lambda_i$ are simple. As the phase
ranges over the fixed interval $[0,P_*]$ and $d_n'$ is bounded
away from zero on the relevant spectral range,
\[
 |\vartheta(t)|\geq c_p|\lambda_j(s(t))-\lambda_i(s(t))|
           \geq c'_p h\min\{t-\alpha,\beta-t\}.
\]
On any subinterval of length $l$ the integral of the minimum
is at least $l^2/4$, by comparison with the distance to the
ends of that subinterval. Thus in \eqref{match:values}
\[
 \exp\left(\int_v^t \vartheta(\tau)\,\dd\tau\right)
 \leq e^{-c_ph(t-v)^2},\qquad
 \|\mathcal G\|_{L^\infty\to L^\infty}\leq C_ph^{-1/2}.
\]
Since $\delta h^{-1/2}=h^{1/4}$, the map
$\xi\mapsto\mathcal G F(\xi)$ is a contraction of the closed
unit ball of $L^\infty$ into itself for large $J$. Its fixed
point satisfies $\|\xi\|_\infty\leq C_ph^{1/4}$ and has one-sided
traces at every cut by \eqref{match:values}. The operator
$\mathcal G$ is independent of $z$ since the radial profile $f$
is fixed throughout the cube. Hence the fixed point depends continuously
on $z$ by uniform contraction, and so do its traces by the
integral formula.

Let $s(T)=s_\nu$ and order the pair so that $\vartheta$ changes from
negative to positive. On the two adjacent intervals $(\alpha,T)$
and $(T,\beta)$, formula \eqref{match:values} gives
\[
 \mathcal J_\nu(z):=\xi(T-)-\xi(T+)
 =\int_\alpha^\beta K_T(v)F(v)\,\dd v,\qquad
 K_T(v)=\exp\left(\int_v^T \vartheta(\tau)\,\dd\tau\right).
\]
Choose $\rho_\nu>0$ independent of $J$ so that
$I_\nu=\{v:|s(v)-s_\nu|<\rho_\nu\}\subset(\alpha,\beta)$
and $\chi_\nu(s(v))=1$ there. On $I_\nu$,
\eqref{transfer:crossing-entry} and \eqref{match:recurrence}
give, uniformly on the parameter cube,
\begin{equation}\label{match:face-force}
 F=z_\nu\delta\,m_{ji}+O_p(h+\delta^2+\delta\|\xi\|_\infty)
   =z_\nu\delta\,m_{ji}+O_p(h).
\end{equation}
Put
\[
 A_\nu=\int_{I_\nu} K_T(v)m_{ji}(s(v),b(v))\,\dd v .
\]
This number is independent of $z$ and satisfies
$c_ph^{-1/2}\leq A_\nu\leq C_ph^{-1/2}$. Indeed, the upper bound
follows from the Gaussian estimate. For large $J$ the interval
$|v-T|\leq h^{-1/2}$ lies in $I_\nu$, and there
$|\vartheta(v)|\leq C_ph|v-T|$, so $K_T(v)$ and $m_{ji}$ are bounded
below by positive constants.

Outside $I_\nu$ we have $|v-T|\geq \rho_\nu/h$ and $F=O_p(\delta)$.
The Gaussian bound and \eqref{match:face-force} now give,
uniformly in $z$,
\[
 \bigl|\mathcal J_\nu(z)-z_\nu\delta A_\nu\bigr|
 \leq C_p\bigl(h^{1/2}+\delta h^{-1}e^{-c_p/h}\bigr).
\]
\begingroup
\postdisplaypenalty=10000
Consequently the continuous map
\[
 z\longmapsto\left(z_\nu-\frac{\mathcal J_\nu(z)}{\delta A_\nu}\right)_\nu
\]
has sup norm $O_p(h/\delta)=O_p(h^{1/4})$ on the cube and hence
maps it into itself for large $J$. At a fixed point, which exists by Brouwer's
theorem, all jumps vanish and $z_\nu=O_p(h^{1/4})$. The columns
are then continuous, hence $C^1$ by \eqref{match:recurrence}.
\endgroup

For this choice of $z$ the metric perturbation is
$O_p(\delta h^{1/4})=O_p(h)$ in every fixed spatial $C^l$ norm.
Thus \eqref{transfer:residual} gives $R_i=O_p(h)$, and
$M=\Phi^*D\Phi+O_p(h+\delta^2)$ yields $E=O_p(h)$.
Now $F=O_p(h)$ in \eqref{match:recurrence}, so
$\|\xi\|_\infty\leq C_p\sqrt h$ by \eqref{match:values}.
This proves \eqref{match:invariance}, including invertibility
for large $J$.
\end{proof}

\subsection{Decay over one circuit}

\begin{proof}[Proof of Proposition~\ref{transfer:annular}]
For any phase away from the crossings, each label $i=2,\ldots,p$
visits every rank in this range once over $p-1$ periods.
Since $b\leq b_+$, we obtain
\begin{align*}
 \int_J^N d_i(t)\,\dd t
 &\geq h^{-1}\int_0^{P_*}d_n(b_+^{-2}\lambda_i(s))\,\dd s
 =J m_p ,\\
 m_p&=\frac{1}{P_*}\int_0^{S_p}\sum_{i=2}^p
       d_n(b_+^{-2}\lambda_i^{\rm ord}(s))\,\dd s .
\end{align*}
By \eqref{angular:uniform} and $d_n(x)\geq\sqrt x-\gamma/2$,
\[
 m_p\geq\frac{\sqrt{c_1}}{b_+(p-1)}
          \sum_{i=1}^{p-1}i^{1/m}-\frac{\gamma}{2}
 \longrightarrow\infty .
\]

Choose $z$ by Lemma~\ref{match:lines}. For arbitrary smooth
mean-zero data at $N$ put $a=W^{-1}y$. By \eqref{transfer:triangular}
and \eqref{match:invariance},
\[
 \dot a_i=\sigma_i a_i+(W^{-1}B_1 w)_i,\qquad
 \sigma_i\leq d_*+\eta_p .
\]
The gap in \eqref{transfer:tail} yields
\[
 e^{\int_t^N\sigma_i(v)\,\dd v}\|w(t)\|_2
 \leq e^{-\eta_p(N-t)}\|w(N)\|_2 .
\]
At $N$, $Z(N)=\Phi(N)$ gives
$|a(N)|+\|w(N)\|_2\leq C_p\|u(N)\|_2$.
By \eqref{match:invariance},
$\int_J^N\sigma_i\,\dd t\geq Jm_p-C_p$ since $Jh=P_*$ depends only on $p$.
Integrating the equation for $a_i$ backwards gives
\begin{align*}
 |a_i(J)|
 &\leq e^{-\int_J^N\sigma_i\,\dd t}
 \left(|a_i(N)|+C_p\delta\|w(N)\|_2
             \int_J^N e^{-\eta_p(N-t)}\,\dd t\right)\\
 &\leq C_p e^{-Jm_p}\|u(N)\|_2 .
\end{align*}
The weighted estimate above gives the same bound for $\|w(J)\|_2$.
Since $u=ZWa+w$, density gives
\[
 \|\cR_{e^J,e^N}\|_{\mathscr H_0\to\mathscr H_0}
 \leq C_p e^{-Jm_p} .
\]

First choose $p$ with $m_p>2q$. For each of the two connecting
paths and the intervening annulus allow a decrease in $f'$ of less
than $\tfrac13\min\{\epsilon,f'_{\rm in}-a_-\}$, where $f'_{\rm in}$
is the incoming slope. Fix the first path using
Lemma~\ref{geom:realization}. For all sufficiently large $J$
we then have \eqref{match:chosen-annulus} since $N=2J$.
The remaining bounds on the annulus follow from
\eqref{geom:scales} and \eqref{geom:angular-speed}. We return to
$H_{\rm in}$ by Lemma~\ref{geom:realization}. This last extension
leaves $\cR_{e^J,e^N}$ unchanged.
\end{proof}

\clearpage
\section{A lower bound for solutions of the Poisson equation}\label{sec:source}

We vary the volume density on a distant annulus without changing
the radial flux. For the resulting metrics, subtracting a radial
function $U_0$ of quadratic growth reduces $\Delta_g u=1$ to
$\rho\Delta_g(u-U_0)=\rho-1$ (Lemma~\ref{poisson:density}).
We estimate the contribution of this annulus to the solution
on a fixed inner sphere.

Fix $0<c<1$. We consider smooth metrics of the form
\[
 g=\rho\,\dd r^2+\rho^{1/m}f(r)^2H,\qquad
 H=H(\log r),\qquad \dd\Vol_H=\sigma,\qquad
 \int_{\Sph}\rho(r,\cdot)\,\dd\mu=1 .
\]
We assume $f=r$, $H=g_0$, $\rho=1$ near the origin and
$cr\leq f(r)\leq r$, $1/2\leq\rho\leq3/2$ everywhere.
Write $L_\rho=\rho\Delta_g$ and $v(r)=v(r,\cdot)\in\mathscr H$.

Let $g$ be such a metric on a closed ball with $\Ric_g\geq0$ and
$f$ concave. Suppose that in a collar of the boundary
\[
 H=H_*,\quad \rho=1,\quad f=as,\quad s=r+r_0,\qquad
 r_0\geq0,\quad c<a\leq1.05c .
\]
Let $S$ be the value of $s$ on the boundary and fix $0<r_*<S-r_0$.
Assume that
\[
 \Ric_{H_*}\geq\tfrac32(m-1)c^2H_*,\qquad
 \lambda_*=\lambda_2(H_*)<2nc^2 .
\]
Choose a real eigenfunction $\varphi$ with
\begin{equation}\label{poisson:phi}
 -\Delta_{H_*}\varphi=\lambda_*\varphi,\qquad
 \int_{\Sph}\varphi\,\dd\mu=0,\qquad \|\varphi\|_2=1 .
\end{equation}
Fix $0\leq\psi\in C_c^\infty((0,1))$, $\psi\not\equiv0$.
For $R>eS$ set $F_R(r,\omega)=\psi(\log(s/R))\varphi(\omega)$
on $R<s<eR$ and $F_R=0$ elsewhere. For $\varepsilon>0$ we impose the
following conditions on the extension
\begin{equation}\label{poisson:metric}
 \begin{gathered}
 H=H_*,\qquad \rho=1+\varepsilon F_R,\qquad
 f''\leq0,\qquad c<f'\leq a,\\
 a-f'=O(\varepsilon),\qquad
 \operatorname{supp}f''\subset\{R/e<s<e^2R\}.
 \end{gathered}
\end{equation}
The $O(\varepsilon)$ bound is uniform in $R$. Fix $C_E\geq1$.
Beyond this annulus we allow any continuation in the class
specified at the start of the section, subject to
$C_E^{-1}g_{\rm Euc}\leq g\leq C_Eg_{\rm Euc}$ on $\Omega_T$.

\begin{proposition}\label{poisson:transmission}
There are $M>e^2$, $R_0>eS$ and $\varepsilon_0,c_{\rm int}>0$
such that for every $R\geq R_0$ and $0<\varepsilon\leq\varepsilon_0$,
$g$ extends smoothly to $S\leq s\leq2MR$ with $\Ric_g\geq0$ and
\eqref{poisson:metric}. For every continuation to $\Omega_T$
with $T+r_0\geq2MR$, the solution $W\in H^1_0(\Omega_T)$ of
$L_\rho W=\varepsilon F_R$ satisfies
\begin{equation}\label{poisson:transmissionbound}
 \|W(r_*)\|_2\geq c_{\rm int}\varepsilon R^{2-\alpha(a)},
 \qquad \alpha(a)=d_n(a^{-2}\lambda_*)<2 .
\end{equation}
\end{proposition}

\subsection{Choice of the cross-section}

\begin{lemma}\label{poisson:slowlink}
For all sufficiently small $c>0$ one can enlarge $\cK$ by a smooth
path from $g_0$ to a metric $H_*$ with $\lambda_2(H_*)<2nc^2$.
On the enlarged family,
\begin{equation}\label{poisson:margin}
 \dd\Vol_H=\sigma,\qquad \Ric_H\geq\tfrac32(m-1)c^2 H .
\end{equation}
In particular,
\begin{equation}\label{poisson:alphagap}
 0<\alpha(a)=d_n(a^{-2}\lambda_*)<2\qquad (a\geq c).
\end{equation}
\end{lemma}

\begin{proof}
Take the path $G_u$ of \eqref{angular:revolution} from $u=1$
to $u=\tau$, where $\tau^{2(m-1)/m}=3c^2/2$. For $z=1-x^2$ we
have $z\leq B_u/u\leq z+u$, so
\[
 v_u:=\frac{\Vol(\Sph,G_u)}{V_m}
 =\frac{\int_{-1}^1 B_u^{(m-2)/2}\,\dd x}
        {\int_{-1}^1 z^{(m-2)/2}\,\dd x}
 \geq u^{(m-2)/2},\qquad
 \lim_{u\downarrow0}\frac{v_u}{u^{(m-2)/2}}=1 .
\]
Lemma~\ref{angular:boundaries} gives
\[
 \operatorname{Sec}_{v_u^{-2/m}G_u}\geq v_u^{2/m}u
 \geq u^{2(m-1)/m}\geq\tfrac32c^2 .
\]
At $u=\tau$ the odd function $x$ has mean zero. Its Rayleigh
quotient for $v_\tau^{-2/m}G_\tau$ is
\[
 v_\tau^{2/m}\frac{\int_{-1}^1 B_\tau^{m/2}\,\dd x}
                    {\int_{-1}^1 x^2 B_\tau^{(m-2)/2}\,\dd x}
 =(m+o(1))\tau^{2(m-1)/m}
 =\bigl(\tfrac32m+o(1)\bigr)c^2
 \qquad(c\downarrow0).
\]
Here $B_\tau/\tau\to z$ uniformly and integration by parts gives
$\int_{-1}^1 z^{m/2}\,\dd x=m\int_{-1}^1 x^2z^{(m-2)/2}\,\dd x$.
Since $3m/2<2n$, the quotient is less than $2nc^2$ for small $c$.
Pull back the rescaled path to volume form $\sigma$ as in
Section~\ref{sec:angular}. Its endpoint $H_*$ has the required
eigenvalue bound, and \eqref{angular:uniform} gives
\eqref{poisson:margin} on the original $\cK$ for small $c$.
Finally, $d_n(2n)=2$ gives \eqref{poisson:alphagap}.
\end{proof}

\subsection{Radial flux and Ricci curvature}

\begin{lemma}\label{poisson:density}
For any metric of the form specified at the start of this section, set
\[
 U_0(r)=\int_0^r f(t)^{-m}\left(\int_0^t f(y)^m\,\dd y\right)\dd t .
\]
Then
\[
 \Delta_g u=1\quad\Longleftrightarrow\quad
 L_\rho(u-U_0)=\rho-1,\qquad
 0\leq U_0(r)\leq\frac{r^2}{2nc^m}.
\]
If $\Delta_g u=b$ on $\Omega_T$, $b\in\{0,1\}$, then for $0<r<T$
\[
 \bar u(r):=\int_{\Sph}u(r,\cdot)\,\dd\mu=u(0)+bU_0(r).
\]
The harmonic restriction operators are contractions on $\mathscr H$
and preserve $\mathscr H_0$.
\end{lemma}

\begin{proof}
We have $\dd\Vol_g=\rho f^m\,\dd r\,\sigma$ and
$g^{rr}=\rho^{-1}$. Hence
\begin{equation}\label{poisson:operator}
 L_\rho u=f^{-m}(f^m u_r)_r+
 f^{-2}\diver_H\!\left(\rho^{(m-1)/m}\nabla_Hu\right).
\end{equation}
Near zero $U_0=r^2/(2n)$. We have $L_\rho U_0=1$ and, since
$cr\leq f(r)\leq r$, $0\leq U_0'(r)\leq r/(nc^m)$.
As $\dd\Vol_H=V_m\,\dd\mu$, the angular divergence in
\eqref{poisson:operator} has zero mean. Thus $L_\rho u=b\rho$
gives $(f^m\bar u')'=bf^m$. The flux vanishes at zero, which
proves the mean identity. For $b=0$ the mean is constant, so the
argument for \eqref{transfer:composition} applies.
\end{proof}

\begin{lemma}\label{poisson:compensation}
There exists $\varepsilon_1>0$ such that for all $R>eS$ and
$0<\varepsilon\leq\varepsilon_1$, the metric extends smoothly to
$s\geq S$ with $\Ric_g\geq0$, \eqref{poisson:metric} and
\[
 |f'-a|+\left|\frac{f}{as}-1\right|\leq C\varepsilon .
\]
Here $C$ is independent of $a,R,r_0$, while $\varepsilon_1$ may
also depend on $a-c$.
\end{lemma}

\begin{proof}
Choose a smooth function $0\leq w\leq1$ supported in $(e^{-1},e^2)$
and equal to one on $[1,e]$. For $s\geq S$ set $x=s/R$ and
\[
 f(r)=RF(x),\qquad
 F(x)=ax-K\varepsilon\int_0^x(x-y)w(y)\,\dd y .
\]
Since $S/R<e^{-1}$, the affine profile continues unchanged up to
$x=e^{-1}$. We have $f'=F'$, $f''=F''/R$ and
\[
 F''=-K\varepsilon w,\qquad
 0\leq a-F'\leq K\varepsilon\|w\|_{L^1},\qquad
 0\leq ax-F\leq K\varepsilon x\|w\|_{L^1}.
\]
Impose $K\varepsilon\leq1$ and $K\varepsilon\|w\|_{L^1}<a-c$.
Then $c<f'\leq a$, hence $cr\leq cs\leq f\leq as\leq r$.
The last inequality follows from $aS\leq S-r_0$ and $a\leq1$
by concavity. The density in \eqref{poisson:metric} has mean
one by \eqref{poisson:phi} and lies in $[1/2,3/2]$ for small
$\varepsilon$.

Compare $\widehat g=R^{-2}g=\rho\,\dd x^2+\rho^{1/m}F^2H_*$
with $\widehat g_1=\dd x^2+F^2H_*$. In an adapted orthonormal
frame, $\Ric_{\widehat g_1}$ is block diagonal with blocks
\[
 -\frac{mF''}{F},\qquad
 \frac{1}{F^2}\left(\Ric_{H_*}
       -\bigl((m-1)(F')^2+FF''\bigr)\Id\right),
\]
where the angular tensor is written in an $H_*$-orthonormal frame.
Both blocks are nonnegative by the bound on $\Ric_{H_*}$ and
$0<F'\leq1.05c$. On $1\leq x\leq e$ they are bounded below by
\[
 \frac{mK\varepsilon}{1.05ce},\qquad
 \frac{(m-1)(3/2-1.05^2)}{(1.05e)^2}\Id ,
\]
respectively. On this fixed annulus $cx\leq F\leq1.05cx$,
$|F''|\leq1$ and $\rho-1=\varepsilon\psi(\log x)\varphi$.
The inverse metrics are uniformly bounded for small $\varepsilon$,
and $\|\widehat g-\widehat g_1\|_{C^2}\leq C\varepsilon$.
The coordinate formula for Ricci curvature therefore gives
\[
 |\Ric_{\widehat g}-\Ric_{\widehat g_1}|_{\widehat g_1}
 \leq C_*\varepsilon
\]
with $C_*$ independent of $K,a,R,r_0$ under the stated bounds.
Fix $K$ with $mK/(1.05ce)>2C_*$. Then take $\varepsilon_1$
small enough to satisfy the preceding restrictions and make
$2C_*\varepsilon_1$ smaller than the angular lower bound.
This gives $\Ric_g\geq0$ on $1\leq x\leq e$ and hence on the
entire extension, since $\rho=1$ elsewhere. The estimates for
$F$ give the asserted bound on $f$.
\end{proof}

\subsection{The estimate on the inner sphere}

Write $\mathcal E_g$ for the Dirichlet form of $g$. Since
$L_\rho=\rho\Delta_g$ and $\dd\Vol_g=\rho f^m\,\dd r\,\sigma$,
the weak equation for $L_\rho W=F$ on $\Omega_T$ is
\begin{equation}\label{poisson:weak}
 \mathcal E_g(W,v)
 =\int_{\Omega_T}\langle\nabla_g W,\nabla_g v\rangle_g\,\dd\Vol_g
 =-\int_{\Omega_T}Fv f^m\,\dd r\,\sigma
 \qquad(v\in H^1_0(\Omega_T)).
\end{equation}
Write $D^{1,2}(\R^n)$ for the completion of $C_c^\infty(\R^n)$
in the Euclidean gradient norm. Integration along rays followed
by Cauchy--Schwarz gives, for $t>0$,
\begin{equation}\label{poisson:trace}
 \|v(t)\|_2^2
 \leq\left(\int_t^\infty r^{-m}\,\dd r\right)
      \int_t^\infty\|v_r(r)\|_2^2r^m\,\dd r
 \leq\frac{t^{2-n}}{(n-2)V_m}\|\nabla v\|_{L^2(\R^n)}^2 .
\end{equation}
This holds first for compactly supported smooth functions and
then by density for $v\in D^{1,2}(\R^n)$.

\begin{lemma}\label{poisson:oldsource}
Suppose $C_E^{-1}g_{\rm Euc}\leq g\leq C_Eg_{\rm Euc}$ on
$\Omega_T$. Let $p=2n/(n+2)$ and $F\in L^p(\Omega_T,\dd x)$.
There is a unique $W\in H^1_0(\Omega_T)$ solving $L_\rho W=F$.
For $0<r_*<T$ its zero extension satisfies
\begin{equation}\label{poisson:energy-bound}
 \|\nabla W\|_{L^2(\R^n)}+\|W(r_*)\|_2
 \leq C(n,C_E,r_*)\|F\|_{L^p(\Omega_T,\dd x)} .
\end{equation}
\end{lemma}

\begin{proof}
By metric comparison and $f^m\leq r^m$, the form
\eqref{poisson:weak} is coercive and the right-hand side is
bounded by Sobolev's inequality. Lax--Milgram gives $W$.
Testing with $W$ yields
\[
 \|\nabla W\|_{L^2}^2\leq C\mathcal E_g(W,W)
 \leq C\|F\|_{L^p}\|W\|_{L^{2n/(n-2)}}
 \leq C'\|F\|_{L^p}\|\nabla W\|_{L^2}.
\]
Now apply \eqref{poisson:trace}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{poisson:transmission}]
Extend the given interior by the cone $\dd s^2+a^2s^2H_*$
for $s\geq S$. Write $\mathcal E_0$ for the Dirichlet form
of this reference metric and $\|v\|_{\mathcal E_0}^2=\mathcal E_0(v,v)$.
Since $ar\leq as\leq r$ on the cone, $\|\cdot\|_{\mathcal E_0}$
is equivalent to the gradient norm on $D^{1,2}(\R^n)$.

We first identify the profile induced on the inner ball by the
source at distance $R$. By \eqref{poisson:trace} there is a unique
$Y\in D^{1,2}(\R^n)$ such that
\begin{equation}\label{poisson:dual}
 \mathcal E_0(Y,v)=\langle\varphi,v(S-r_0)\rangle_{\mathscr H}
 \qquad(v\in D^{1,2}(\R^n)).
\end{equation}
Testing with a smooth function supported near $s=S$ with
trace $\varphi$ gives $Y\neq0$. Radial tests give
$(f_0^m\bar Y')'=0$ on $(0,\infty)$, where $f_0$ denotes the
reference profile. Smoothness near zero and Sobolev integrability
at infinity imply $\bar Y=0$.
Moreover $\|Y(r_*)\|_2>0$. Otherwise Dirichlet uniqueness on
$\Omega_{r_*}$ and unique continuation \cite{Aronszajn} would
give $Y=0$ on $\Omega_{S-r_0}$, where it is harmonic. Its trace
at $s=S$ would vanish, and \eqref{poisson:dual} with $v=Y$
would yield $Y=0$ everywhere.

Consider any $v\in D^{1,2}(\R^n)$ harmonic on the reference cone
$s>S$ with $\bar v(S-r_0)=0$. The mean stays zero, since the
radial solutions are linear combinations of $1$ and $s^{2-n}$
and $v\in L^{2n/(n-2)}(\R^n)$. Take an orthonormal eigenbasis
$(e_i)_{i\geq2}$ of $\mathscr H_0$ for $-\Delta_{H_*}$ with
$e_2=\varphi$. The coefficients
$v_i(s)=\langle v(s-r_0),e_i\rangle_{\mathscr H}$ satisfy
\[
 (s^m v_i')'=a^{-2}\lambda_i(H_*)s^{m-2}v_i,\qquad
 v_i(s)=v_i(S)(s/S)^{-q_i},\qquad
 q_i=n-2+d_n(a^{-2}\lambda_i(H_*)).
\]
Again Sobolev integrability excludes the growing solution.
For $L\geq S$, integration by parts gives
\[
 E_i(L):=\int_L^\infty\left(|v_i'|^2+
 \frac{\lambda_i(H_*)}{a^2s^2}|v_i|^2\right)s^m\,\dd s
 =q_i L^{n-2}|v_i(L)|^2
 =\left(\frac LS\right)^{n-2-2q_i}E_i(S).
\]
By Parseval's identity $V_m a^m\sum_i E_i(S)\leq\|v\|_{\mathcal E_0}^2$.
Since $q_i\geq q_2=n-2+\alpha$, where $\alpha=\alpha(a)$, and
$\lambda_i(H_*)\geq\lambda_*>0$, summing gives
\begin{equation}\label{poisson:dual-tail}
 \|\nabla v\|_{L^2(s>L,\dd x)}
 +\|s^{-1}v\|_{L^2(s>L,\dd x)}
 \leq C_{\rm int}L^{-\nu}\|v\|_{\mathcal E_0},\qquad
 \nu=\frac{n-2}{2}+\alpha .
\end{equation}

Now use the extension of Lemma~\ref{poisson:compensation} up to
$s=2MR$, with $M>e^2$, $R>eS$ and $0<\varepsilon\leq\varepsilon_1$.
Consider any continuation as in the proposition. Extend $W$ by
zero outside $\Omega_T$. By Lemma~\ref{poisson:oldsource} and
$|\operatorname{supp}F_R|\leq CR^n$,
\[
 \|\nabla W\|_{L^2(\R^n)}\leq C\varepsilon R^{(n+2)/2}.
\]
Choose a smooth cutoff $\chi$ equal to one for $s\leq MR$ and
zero for $s\geq2MR$, with $|\chi'|\leq C/(MR)$. For any $v$ as
above, $\chi v\in H^1_0(\Omega_T)$. Since $\chi=1$ on the support
of $F_R$, angular integration in \eqref{poisson:weak} selects
only $v_2$. Using \eqref{poisson:dual} we find
\begin{equation}\label{poisson:direct}
 \begin{aligned}
 -\mathcal E_g(W,\chi v)
 &=D_R v_2(S)=D_R\mathcal E_0(Y,v),\\
 D_R&=\varepsilon V_m S^{q_2}\int_R^{eR}
 \psi\bigl(\log(s/R)\bigr)f(s-r_0)^m s^{-q_2}\,\dd s .
 \end{aligned}
\end{equation}
Since $f(s-r_0)\geq cs$ on the extension and $m-q_2=1-\alpha$,
\[
 D_R\geq c_1\varepsilon R^{2-\alpha},\qquad
 c_1=V_m S^{q_2}c^m\int_1^e\psi(\log y)y^{1-\alpha}\,\dd y>0 .
\]

By \eqref{poisson:direct},
\[
 \mathcal E_0(W+D_RY,v)
 =\mathcal E_0(W,(1-\chi)v)
    +(\mathcal E_0-\mathcal E_g)(W,\chi v).
\]
The first term is supported in $s\geq MR$. In the second term
the forms agree for $s\leq R/e$. On $R/e<s<2MR$ their
coefficient matrices in Cartesian coordinates differ by
$O(\varepsilon)$ because $cs\leq f\leq as\leq r$ and
$|\rho-1|+|f/(as)-1|\leq C\varepsilon$. Using
\eqref{poisson:dual-tail}, $|\chi'|\leq C/s$ and
$(n+2)/2-\nu=2-\alpha$, we get
\begin{align*}
 |\mathcal E_0(W+D_RY,v)|
 &\leq C_{\rm int}\|\nabla W\|_{L^2}
       \bigl((MR)^{-\nu}+\varepsilon R^{-\nu}\bigr)
       \|v\|_{\mathcal E_0}\\
 &\leq C'_{\rm int}(M^{-\nu}+\varepsilon)
               \varepsilon R^{2-\alpha}\|v\|_{\mathcal E_0}.
\end{align*}

Minimize $\|v\|_{\mathcal E_0}$ subject to $v=W+D_RY$ on
$\Omega_{S-r_0}$. This affine subspace contains $W+D_RY$
and is closed by Sobolev's inequality. The minimizer is harmonic
on the reference cone and satisfies
$\mathcal E_0(W+D_RY,v)=\|v\|_{\mathcal E_0}^2$ by orthogonality.
Also $\bar W=0$ since averaging \eqref{poisson:operator} gives
$(f^m\bar W')'=0$, the flux vanishes at the origin and $W$
has zero boundary values.
Thus $\bar v(S-r_0)=0$, and the preceding estimate applies.
Together with \eqref{poisson:trace} it gives
\[
 \|W(r_*)+D_RY(r_*)\|_2
 \leq C''_{\rm int}(M^{-\nu}+\varepsilon)\varepsilon R^{2-\alpha}.
\]
The constant is independent of $M,R,T,\varepsilon$ and the
continuation. Take $R_0=2eS$ and $c_{\rm int}=c_1\|Y(r_*)\|_2/2$.
Choose $M$ large and then $0<\varepsilon_0\leq\varepsilon_1$
small enough that
$C''_{\rm int}(M^{-\nu}+\varepsilon_0)\leq c_{\rm int}$.
The lower bound on $D_R$ now gives \eqref{poisson:transmissionbound}.
\end{proof}

\clearpage
\section{Construction of the complete metric}\label{sec:joint}

To prove Theorem~\ref{thm:main} we alternate the extensions of
Sections~\ref{sec:source} and~\ref{sec:transfer}. The first makes
the solution of the Poisson equation with zero boundary values
large on a fixed inner sphere. The second suppresses the effect
on that sphere of any polynomially bounded boundary data of mean
zero.

\begin{proposition}\label{joint:construction}
There is a smooth metric of the form considered in
Section~\ref{sec:source}, Euclidean near the origin, such that
for some $C_E\geq1$
\[
 \Ric_g\geq0,\qquad C_E^{-1}g_{\rm Euc}\leq g\leq C_Eg_{\rm Euc},
 \qquad \sup_{r>0}\|\rho(r,\cdot)\|_{C^1(\Sph)}<\infty .
\]
For some $r_*>0$ and $R_j\to\infty$, the solutions
\[
 L_\rho V_j=\rho-1\quad\text{in }\Omega_{R_j},\qquad
 V_j=0\quad\text{on }\partial\Omega_{R_j}
\]
and the harmonic restriction maps satisfy
\begin{equation}\label{joint:two}
 \|V_j(r_*)\|_2>j,\qquad
 \|\cR_{r,R_j}|_{\mathscr H_0}\|\leq R_j^{-j}
 \quad(0<r\leq\sqrt{R_j}).
\end{equation}
\end{proposition}

\subsection{Choice of the annuli}

\begin{proof}[Proof of Proposition~\ref{joint:construction}]
Choose $c>0$ so small that $1.1c<1$ and
Lemma~\ref{poisson:slowlink} applies. Enlarge $\cK$ as in that
lemma and fix the resulting $H_*$, an eigenfunction $\varphi$ as in
\eqref{poisson:phi} and a cutoff $\psi$ as in Section~\ref{sec:source}.
In \eqref{geom:slope-range} take
\[
 a_-=c,\qquad b_+=1.1c,\qquad
 \kappa=\tfrac32(m-1)c^2 .
\]
Here $1.1^2<3/2$. Keep $H$ in a neighborhood of $\cK$ on which
the metrics are uniformly comparable to $g_0$. Together with
$cr\leq f\leq r$ and $1/2\leq\rho\leq3/2$, this fixes $C_E$
independently of the annuli.

Fix $r_*>0$ and start with a Euclidean ball containing $r=r_*$.
With $H=g_0$ and $\rho=1$, decrease $f'$ smoothly from $1$ to
$1.05c$ and continue $f$ affinely until $f/r\leq1.1c$. The
sectional curvatures $-f''/f$ and $(1-(f')^2)/f^2$ are nonnegative.
Apply Lemma~\ref{geom:realization} along the path from $g_0$ to
$H_*$, reparametrized to be constant near the endpoints. For
this and all subsequent extensions prescribe positive upper bounds
on the decreases of $f'$ with sum less than $c/32$. By concavity,
throughout these extensions we have
\[
 c<1.05c-c/32\leq f'\leq f/r\leq1.1c .
\]

At the start of stage $j$, assume the outer collar has
\[
 H=H_*,\qquad \rho=1,\qquad f=a_js,\qquad
 s=r+r_{0,j},\quad c<a_j\leq1.05c,\quad r_{0,j}\geq0 .
\]
Indeed $a_jr_{0,j}=f-rf'\geq0$. Let $M_j$, $c_{{\rm int},j}$,
$R_{0,j}$ and $\varepsilon_{0,j}$ be the constants of
Proposition~\ref{poisson:transmission} for this interior. Choose
$0<\varepsilon_j\leq\min\{2^{-j},\varepsilon_{0,j}\}$ small
enough to meet the bounds on $\rho$ and the decrease in $f'$.

Denote by $S_i$ the parameter $R$ in \eqref{poisson:metric} at
stage $i$, with shift $r_{0,i}$. The sum of the earlier sources is
the compactly supported function
\[
 G_{j-1}=\sum_{i<j}\varepsilon_i F_{S_i}.
\]
Since $\alpha(a_j)<2$ by \eqref{poisson:alphagap}, we may choose
$S_j\geq R_{0,j}$ so large that
\[
 c_{{\rm int},j}\varepsilon_j S_j^{2-\alpha(a_j)}
 >j+C(n,C_E,r_*)\|G_{j-1}\|_{L^{2n/(n+2)}(\R^n)},
\]
using the constant in \eqref{poisson:energy-bound}.
Extend the metric by \eqref{poisson:metric} up to $s=2M_jS_j$.
For any continuation to a larger ball with no further source,
let $V$ and $W$ solve the zero Dirichlet problems for $L_\rho$
with right-hand sides $\rho-1$ and $\varepsilon_j F_{S_j}$,
respectively. Since $L_\rho(V-W)=G_{j-1}$, the two estimates
\eqref{poisson:transmissionbound} and \eqref{poisson:energy-bound}
give
\[
 \|V(r_*)\|_2\geq\|W(r_*)\|_2-\|(V-W)(r_*)\|_2>j .
\]

The new outer collar has $H=H_*$, $\rho=1$ and $f''=0$ since
$M_j>e^2$. Lemma~\ref{poisson:density} gives the mean identity
required by Proposition~\ref{transfer:annular}. Apply that
proposition with $q=j$, choosing $p_j\geq j+2$ large enough for
the required decay. On both connecting paths and
the annulus between them we impose, with $t=\log r$ and $k=-rf''$,
\begin{equation}\label{joint:speeds}
 \max_{1\leq l\leq j}\|\partial_t^l H\|_{C^j(\Sph)}
 +\max_{0\leq l\leq j}|\partial_t^l k|\leq 1/j .
\end{equation}
In Lemma~\ref{geom:realization} each $t$-derivative introduces
a factor $D^{-1}$. On the annulus the phase in
\eqref{geom:scales} is affine in $t$ with slope $h$, and the
cutoffs multiplying $G_{p_j}h^2$ have bounded derivatives
independent of $J_j$. Thus we can arrange \eqref{joint:speeds}
by increasing the traversal times and $J_j$. By
\eqref{geom:angular-speed} we also require
$\|H(t)-H_{p_j}(s(t))\|_{C^j(\Sph)}\leq1/j$ throughout
$J_j\leq t\leq2J_j$.

Take $J_j\geq j$ large enough that the new annulus lies beyond
the given collar and all these estimates hold. Set $R_j=e^{2J_j}$.
The extension returns to $H_*$ on an affine collar past $R_j$.
It has $\rho=1$ throughout, so the estimate for $V$ applies on
$\Omega_{R_j}$ and gives $\|V_j(r_*)\|_2>j$. By
\eqref{match:chosen-annulus} and \eqref{transfer:composition},
\[
 \|\cR_{r,R_j}|_{\mathscr H_0}\|
 \leq\|\cR_{\sqrt{R_j},R_j}|_{\mathscr H_0}\|
 \leq R_j^{-j}\qquad(0<r\leq\sqrt{R_j}).
\]
Both estimates depend only on the metric on $\Omega_{R_j}$.

All joins are smooth and the annuli leave every compact set.
The supports of the $F_{S_j}$ are disjoint, so
\eqref{poisson:metric} gives the uniform $C^1(\Sph)$ bound on
$\rho$.
\end{proof}

\subsection{The two equations}\label{joint:means}

The metric of Proposition~\ref{joint:construction} is complete
by comparison with $g_{\rm Euc}$. Since
$\Omega_{R/\sqrt{C_E}}\subset B_g(0,R)$,
\[
 \Vol_g B_g(0,R)\geq C_E^{-n}\omega_n R^n,\qquad \AVR(\R^n,g)>0 .
\]
We prove a slightly stronger statement, with the growth bound
imposed only on spherical $L^2$ means. We shall use this form
in Remark~\ref{rem:analytic}.
Suppose $\Delta_g u=b$, $b\in\{0,1\}$, and
$\|u(r)\|_2=O(r^d)$ as $r\to\infty$. With $U_0$ as in
Lemma~\ref{poisson:density}, set
\[
 w=u-u(0)-bU_0,\qquad D=\max\{d,2\}.
\]
Then $w(r)\in\mathscr H_0$, $\|w(r)\|_2=O(r^D)$ at infinity
and $L_\rho w=b(\rho-1)$. Since $w-bV_j$ is harmonic on
$\Omega_{R_j}$, \eqref{joint:two} gives, for fixed $r>0$ and
all sufficiently large $j$,
\[
 \|w(r)-bV_j(r)\|_2
 =\|\cR_{r,R_j}w(R_j)\|_2
 \leq C_u R_j^{D-j}\longrightarrow0 .
\]
If $b=0$, then $u=u(0)$. If $b=1$, taking $r=r_*$
contradicts $\|V_j(r_*)\|_2>j$. In particular these conclusions
hold for any solution of polynomial growth, since
$d_g(0,x)\asymp |x|$.

\subsection{Volume coordinates}

We use the following change of variables both here and in
Section~\ref{sec:endpoints}.

\begin{lemma}\label{joint:volume}
Let $a$ be smooth on $\R^n$, equal to one near zero, and suppose
\[
 0<c_1\leq a\leq c_2,\qquad
 \sup_{r>0}\|\nabla_{g_0}a(r,\cdot)\|_\infty<\infty.
\]
There is a smooth bi-Lipschitz diffeomorphism $F$ of $\R^n$,
equal to the identity near zero, such that $F^*(a\,\dd x)=\dd y$.
If $a(r,\cdot)\to1$ in $C^1(\Sph)$, then $DF(y)\to I$ at infinity.
\end{lemma}

\begin{proof}
Define $G=F^{-1}$ along each ray by
\begin{equation}\label{joint:angular}
 G(r\omega)=t(r,\omega)\omega,\qquad
 t^n=n\int_0^r a(s,\omega)s^{n-1}\,\dd s .
\end{equation}
Then $t\asymp r$, $t_r=a(r,\omega)(r/t)^{n-1}\asymp1$ and
\[
 t^{n-1}\nabla_{g_0}t
 =\int_0^r\nabla_{g_0}a(s,\omega)s^{n-1}\,\dd s=O(r^n).
\]
In orthonormal polar frames,
\[
 DG=\begin{pmatrix}
 t_r&r^{-1}\dd_\omega t\\
 0&(t/r)I
 \end{pmatrix},
 \qquad \det DG=t_r(t/r)^{n-1}=a .
\]
Each ray maps bijectively onto itself, $G$ is the identity near
zero and both $DG$ and its inverse are uniformly bounded. Thus
$F$ is smooth and bi-Lipschitz, and $F^*(a\,\dd x)=\dd y$.
If $a(r,\cdot)\to1$ in $C^1$, the two integrals above, divided by
$r^n$, give $t/r\to1$ and $r^{-1}\dd_\omega t\to0$ uniformly.
Thus $t_r\to1$ and $DF\to I$.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:main}]
Apply Lemma~\ref{joint:volume} to $a=\rho(f/r)^m$, the density
of $\dd\Vol_g$ with respect to $\dd x$. Its hypotheses follow
from Proposition~\ref{joint:construction} and $cr\leq f\leq r$.
Then $\bar g=F^*g$ has volume form $\dd y$, and
\eqref{intro:coordinate} gives
\[
 A=\bar g^{-1},\qquad \det A=1,\qquad L_A=\Delta_{\bar g}.
\]
By interior regularity, if $L_Au=b$ weakly for a constant $b$,
then $u$ is smooth and $\Delta_g(u\circ G)=b$. Since $G$ is
bi-Lipschitz and fixes zero, \eqref{intro:elliptic-conclusions}
follows from Section~\ref{joint:means}.
\end{proof}

\resultbookmark{rem:analytic}{Remark}
\begin{remark}\label{rem:analytic}
Conjecture~\ref{conj:elliptic} fails even for real analytic
coefficients with globally bounded derivatives of every order.
For every $n\geq3$ there is a symmetric uniformly elliptic field
$B$ of this class on $\R^n$ such that
\[
 \det B=1,\qquad
 \cH_d(B)=\spanof\{1\},\qquad
 \mathcal P_d(B;1)=\varnothing\qquad(0\leq d<\infty).
\]
\end{remark}

\begin{proof}
We approximate $A$ by an analytic field with an error small
enough to correct any polynomially growing solution by a
function of finite energy. First we verify
\begin{equation}\label{joint:derivatives}
 |\partial^\alpha A(x)|\leq C_\alpha(1+|x|)^{-|\alpha|}
 \qquad(\alpha\in\mathbb N_0^n).
\end{equation}
All derivatives of $H$, $\rho$ and $k=-rf''$ in $(\log r,\omega)$
are bounded. On the annuli of Proposition~\ref{transfer:annular}
and the connecting paths this follows from compactness of
$\cK$, the approximation of $H$ by $H_{p_j}$ on the loops and
\eqref{joint:speeds} for $j$ greater than the order of differentiation.
On the source annuli, \eqref{poisson:metric} and the construction in
Lemma~\ref{poisson:compensation} give
\[
 \rho-1=\varepsilon\psi(\log(s/R))\varphi,\qquad
 k=K\varepsilon(r/R)w(s/R).
\]
Here $K,w$ are fixed for all stages, $r/R\leq s/R\leq e^2$
on the supports and $(r\partial_r)^l(s/R)=r/R$ for $l\geq1$.
The identities
\[
 r\partial_r f'=-k,\qquad r\partial_r(f/r)=f'-f/r
\]
give the same bounds for $f/r$. In Cartesian coordinates $g$
is the orthogonal sum of $\rho$ in the radial direction and
$\rho^{1/m}(f/r)^2H$ on $\omega^\perp$. Each Cartesian derivative
introduces a factor $r^{-1}$ away from zero. Thus $g$ and
$a=\rho(f/r)^m$ satisfy the bounds in \eqref{joint:derivatives}.

By \eqref{joint:angular},
\[
 G(x)=x\left(n\int_0^1 a(sx)s^{n-1}\,\dd s\right)^{1/n}.
\]
Differentiating under the integral and using
$s/(1+s|x|)\leq1/(1+|x|)$ gives \eqref{joint:derivatives} for
$DG$. Since $DF=(DG\circ F)^{-1}$ is bounded and
$|F(y)|\asymp|y|$, induction gives the same estimates for $DF$.
They carry over to $A=(F^*g)^{-1}$.

For $\eta(x)=e^{-|x|^2}$ and standard Gaussian measure $\gamma$
on $\R^n$, put
\[
 C(x)=\int_{\R^n} A(x+\eta(x)z)\,\dd\gamma(z),\qquad
 B(x)=(\det C(x))^{-1/n}C(x).
\]
The field $C$ has the same ellipticity bounds as $A$. Its
derivatives of every order are bounded by \eqref{joint:derivatives},
the bounded derivatives of $\eta$ and finiteness of all Gaussian
moments. After the change of variables $y=x+\eta(x)z$,
the kernel is
\[
 (2\pi)^{-n/2}\eta(x)^{-n}
 \exp\left(-\frac{\sum_i(y_i-x_i)^2}{2\eta(x)^2}\right).
\]
With $\eta(x)=\exp(-\sum_i x_i^2)$, this kernel is holomorphic
in $x$. In a small complex neighborhood of each real point,
$\operatorname{Re}(\eta^{-2})$ is bounded below by a positive
constant, so the kernel is dominated by $C_0e^{-c_0|y|^2}$.
Thus $C$ is real analytic. The normalization $Q\mapsto(\det Q)^{-1/n}Q$
is analytic on the positive cone and preserves uniform ellipticity
up to a change of constants. It follows that $B$ has the asserted regularity
and $\det B=1$. Since $\det A=1$,
\[
 |B(x)-A(x)|\leq C_1|C(x)-A(x)|
 \leq C_2\|\nabla A\|_\infty e^{-|x|^2}.
\]

Let $u\in\mathcal P_d(B;b)$, $b\in\{0,1\}$. Caccioppoli's
inequality gives, for $R\geq1$,
\[
 \|\nabla u\|_{L^2(B_R)}
 \leq C'\bigl(R^{-1}\|u\|_{L^2(B_{2R})}+R^{1+n/2}|b|\bigr).
\]
The right side grows at most polynomially. Summing over dyadic
annuli and using the exponential bound on $B-A$ gives
$(B-A)\nabla u\in L^2(\R^n)$. By Lax--Milgram there is
$z\in D^{1,2}(\R^n)$ such that
\[
 L_A z=\diver((B-A)\nabla u),\qquad L_A(u+z)=b .
\]
Interior regularity gives smoothness of $u$ and $u+z$.
Since $G$ is bi-Lipschitz, composition with $G$ is bounded on
$D^{1,2}$ by change of variables and density. By \eqref{poisson:trace},
\[
 \|(z\circ G)(r)\|_2\leq C r^{(2-n)/2}\|\nabla z\|_{L^2}.
\]
Thus $(u+z)\circ G$ solves the geometric equation with right-hand
side $b$ and has polynomially bounded spherical $L^2$ means at
infinity. By Section~\ref{joint:means}, $b=0$ and $u+z$ is
constant. Consequently $L_Bz=0$. Testing with $z$ by density
in $D^{1,2}$ gives $\nabla z=0$, whence $z=0$ by Sobolev's
inequality. This proves the assertion.
\end{proof}

\subsection{Degrees on the tangent cones}

For the metric above,
\begin{equation}\label{joint:ray}
 \mathcal D(\R^n,g)=\{0\}\cup[d_0,\infty)
 \quad\text{for some }d_0>0 .
\end{equation}
To see this, consider the set of limits of the angular metrics
at infinity,
\[
 \mathcal K_\infty=\bigcap_{T>0}\overline{\{H(t):t\geq T\}},
\]
where the closure is in $C^\infty$. At stage $j$, $H$ lies in
$\cK$ except on the loop, where it is within $1/j$ of $H_{p_j}$
in $C^j$. Thus the path is relatively compact and
$\mathcal K_\infty\subset\cK$.
As a decreasing intersection of nonempty compact connected sets,
$\mathcal K_\infty$ is nonempty, compact and connected.

By concavity $f(r)/r\to a=\lim_{r\to\infty}f'(r)\geq c$.
Also $\rho\to1$ uniformly and $\partial_t H\to0$ in $C^0$.
If $t_i\to\infty$ and $H(t_i)\to H_\infty$, then with
$r=e^{t_i}y$ we have, uniformly on compact annuli,
\[
 e^{-2t_i}g\longrightarrow \dd y^2+a^2y^2H_\infty .
\]
Indeed $H(t_i+\log y)\to H_\infty$ uniformly there. The common
Euclidean comparison confines minimizing curves between points
in a fixed ball to a larger fixed ball. If a curve enters
$\{y<\eta\}$, the segment from its first entry to its last exit
can be replaced by a path of length at most $C\eta$ in either
metric. Letting $\eta\downarrow0$ gives convergence of distances
also across the vertex. Thus the tangent cones are precisely the
cones with cross-sections $(\Sph,a^2H_\infty)$,
$H_\infty\in\mathcal K_\infty$.

For each $i\geq2$ the set
\[
 I_i=\{d_n(a^{-2}\lambda_i(H)):H\in\mathcal K_\infty\}
\]
is a compact interval by min--max and connectedness. Moreover,
$I_i\cap I_{i+1}\ne\varnothing$. Indeed, for $p_j>i$ the reference
loop must have $\lambda_i=\lambda_{i+1}$ at some phase, since an
open gap throughout would make the first $i$ lines invariant as
a set under continuation over one period, contrary to
Proposition~\ref{angular:program}. At these phases
the actual metrics differ from the reference metrics by at most
$1/j$ in $C^j$. A subsequential limit in $\mathcal K_\infty$
therefore has the same equality. By \eqref{angular:uniform},
$\min I_2>0$ and $\min I_i\to\infty$. Hence
$\bigcup_{i\geq2} I_i=[\min I_2,\infty)$, as claimed.

\clearpage
\section{Polynomial growth under periodic approximation}\label{sec:positive}

We prove Theorem~\ref{orders} by prescribing the moments of a
solution on one ellipsoid. These moments and the data control
its growth on larger concentric balls. The same estimate
holds when we replace $A$ outside a large ball by a suitable
constant matrix. For the modified operator we can prescribe the
moments by correcting harmonic polynomials.

All coefficient fields in this section are measurable, real and
symmetric, with bounds \eqref{ell} on their domains.
Fix a noninteger $d>0$ and put $k=\lfloor d\rfloor$. Write
\[
 \normav{u}{E}=\left(\avint_E |u|^2\,\dd x\right)^{1/2},
 \qquad m_u(R)=\normav{u}{B_R}.
\]
Let $P_k$ be the orthogonal projection in $L^2(B_1)$ onto the
space $\mathscr Y_k$ of harmonic polynomials of degree at most
$k$. For a constant matrix $\lambda I\leq C\leq\Lambda I$, set
\[
 T_C=\Lambda^{-1/2}C^{1/2},\qquad
 \Pi_C u=P_k[u(T_C\,\cdot)] .
\]
Thus $T_CB_1\subset B_1$ and
$\Delta(u\circ T_C)=\Lambda^{-1}(L_Cu)\circ T_C$.

\begin{proposition}\label{prop:moments}
There exists $\varepsilon_d=\varepsilon_d(n,\lambda,\Lambda)>0$
such that if $A$ satisfies \eqref{ell} and \eqref{small}, one can choose
$R_0\geq1$ and a constant matrix $\lambda I\leq C\leq\Lambda I$
with the following property. For all data satisfying \eqref{data}
and every $H\in\mathscr Y_k$, there is a unique entire weak solution
of
\[
 L_Au=f+\diver F,\qquad m_u(R)=O(R^d)\quad(R\to\infty),\qquad
 \Pi_C[u(R_0\,\cdot)]=H .
\]
Moreover,
\begin{equation}\label{moments:bound}
 |u(x)|\leq K\bigl(M+\normav{H}{B_1}\bigr)(1+|x|)^d
 \quad\text{for a.e. }x ,
\end{equation}
where $K$ depends only on $n,\lambda,\Lambda,d$ and $R_0$.
\end{proposition}

\subsection{Compactness on a fixed ball}
For a $\tau$-periodic field $D$ satisfying \eqref{ell}, set
$P(y)=D(\tau y)$ and $Q=(0,1)^n$. Given $p\in\R^n$, let $\chi_p$
be the mean-zero minimizer of
\[
 \int_Q (p+\nabla\chi)\cdot P(p+\nabla\chi)\,\dd y,
 \qquad \chi\in H^1_{\rm per}(Q).
\]
Coercivity on the mean-zero subspace gives existence and uniqueness.
The cell equation and the effective matrix $\widehat D$ are given by
\[
 \diver\bigl(P(p+\nabla\chi_p)\bigr)=0,\qquad
 \widehat Dp=\int_Q P(p+\nabla\chi_p)\,\dd y .
\]
The first identity holds on $\R^n$ by periodicity. Uniqueness
under the mean-zero condition gives linearity in $p$. Testing
the cell equation with $\chi_{p'}$ gives
\[
 p'\cdot\widehat Dp=\int_Q(p'+\nabla\chi_{p'})\cdot
                              P(p+\nabla\chi_p)\,\dd y .
\]
Hence $\widehat D$ is symmetric. Jensen's inequality and the
competitor $\chi=0$ give $\lambda I\leq\widehat D\leq\Lambda I$.
Replacing $D$ by $D(R\,\cdot)$ and $\tau$ by $\tau/R$ leaves
the cell problem unchanged.

After rescaling, the interface between $A$ and the exterior
constant matrix may lie inside the ball. The next lemma allows
both the radius of the interface and the periodic field to vary.

\begin{lemma}\label{periodic-lemma}
Fix $L>1$. Let $a_i$ on $B_L$ and $D_i$ on $\R^n$ satisfy
\eqref{ell}, with $D_i$ periodic of period $\tau_i\to0$ and
$C_i=\widehat D_i\to C$. Suppose that for some $r_i\in[0,L]$,
\begin{equation}\label{periodic-sequence}
 \int_{B_{r_i}}|a_i-D_i|\,\dd x\longrightarrow0,\qquad
 a_i=C_i\quad\text{on }B_L\setminus B_{r_i}.
\end{equation}
If $u_i\in H^1_{\loc}(B_L)$ are bounded in $L^2(B_L)$ and
$L_{a_i}u_i\to0$ in $H^{-1}(B_L)$, a subsequence converges
strongly in $L^2_{\loc}(B_L)$ to a $C$-harmonic function.
\end{lemma}

\begin{proof}
Write $g_i=L_{a_i}u_i$ and $J_i=a_i\nabla u_i$. Testing with
$\zeta^2u_i$, $\zeta\in C_c^\infty(B_L)$, and absorbing the
terms linear in $\|\zeta\nabla u_i\|_2$ gives
\[
 \|\zeta\nabla u_i\|_2\leq
 K_\zeta\bigl(\|u_i\|_{L^2(B_L)}+\|g_i\|_{H^{-1}(B_L)}\bigr).
\]
Rellich compactness yields, along a subsequence,
\[
 r_i\to r,\qquad u_i\to u\text{ in }L^2_{\loc},\qquad
 \nabla u_i\rightharpoonup\nabla u,\quad J_i\rightharpoonup J
 \quad\text{in }L^2_{\loc}.
\]
Since $g_i\to0$ in $H^{-1}(B_L)$, we have $\diver J=0$
throughout $B_L$. On compact subsets of $\{r<|x|<L\}$ we have
$a_i=C_i$ for all large $i$, so $J=C\nabla u$ there.
The sphere $|x|=r$ has measure zero, so this settles the case
$r=0$. Suppose $r>0$.

For a coordinate vector $e$ let $\chi_{i,e}$ be the cell
minimizer for $D_i$. Put
\[
 w_i(x)=e\cdot x+\tau_i\chi_{i,e}(x/\tau_i),\qquad
 q_i=D_i\nabla w_i,\qquad \diver q_i=0.
\]
By the cell energy estimate and Poincar\'e's inequality,
$\|\chi_{i,e}\|_{H^1(Q)}$ is bounded independently of $i$. Summing over
cells gives local $L^2$ bounds for $\nabla w_i,q_i$ and
\[
 w_i\to e\cdot x,\qquad q_i\rightharpoonup Ce
 \qquad\text{in }L^2_{\loc}(\R^n).
\]
Indeed, $q_i-C_i e$ has mean zero on every cell. Subtracting
the cell averages of a smooth test function of compact support
leaves an error of order $\tau_i$ in the integral. The weak
convergence follows by density.

Since $L_{D_i}w_i=0$, the interior estimate of Meyers
\cite[Theorem~2]{Meyers}, applied to $D_i/\Lambda$ with initial
exponent $2$, bounds $\nabla w_i$ locally in $L^{2+\sigma}$ for
some $\sigma=\sigma(n,\lambda,\Lambda)>0$. On each compact set $K\subset B_r$,
\eqref{periodic-sequence} and the uniform bounds on the coefficients
give $a_i-D_i\to0$ in every finite $L^p(K)$, since
$K\subset B_{r_i}$ eventually. With $p=2(2+\sigma)/\sigma$,
\[
 \|a_i\nabla w_i-q_i\|_{L^2(K)}
 \leq \|a_i-D_i\|_{L^p(K)}\|\nabla w_i\|_{L^{2+\sigma}(K)}
 \longrightarrow0.
\]
Thus in $B_r$ we have $a_i\nabla w_i\rightharpoonup Ce$ locally
in $L^2$ and $L_{a_i}w_i\to0$ locally in $H^{-1}$.

For $\phi\in C_c^\infty(B_r)$, test the equations for $u_i$ and
$w_i$ with $\phi w_i$ and $\phi u_i$, respectively. By symmetry,
\[
 \int (u_i a_i\nabla w_i-w_iJ_i)\cdot\nabla\phi\,\dd x
 =\langle g_i,\phi w_i\rangle-\langle L_{a_i}w_i,\phi u_i\rangle
 \longrightarrow0,
\]
since both tests are bounded in $H^1_0$ on a fixed ball compactly
contained in $B_r$. The strong convergence of $u_i,w_i$ gives
\[
 0=\int (uCe-(e\cdot x)J)\cdot\nabla\phi\,\dd x
  =\int\phi\,(J-C\nabla u)\cdot e\,\dd x .
\]
Thus $J=C\nabla u$ almost everywhere in $B_L$. The identity
$\diver J=0$ gives $L_Cu=0$ across the interface as well.
\end{proof}

\subsection{An estimate on three balls}

\begin{lemma}\label{three}
There are $L>1$, $\delta>0$ and $c>0$, depending only on
$n,\lambda,\Lambda,d$, with the following property. Let $a$ on
$B_L$ and a $\tau$-periodic field $D$ on $\R^n$ satisfy \eqref{ell},
and put $C=\widehat D$. Suppose that, for some $r\in[0,L]$,
\[
 \tau\leq\delta,\qquad
 \frac1{|B_L|}\int_{B_r}|a-D|\,\dd x\leq\delta,\qquad
 a=C\quad\text{on }B_L\setminus B_r.
\]
If $u\in H^1_{\loc}(B_L)\cap L^2(B_L)$ satisfies
\[
 m_u(L)\leq 2L^d m_u(1),\qquad
 \|L_a u\|_{H^{-1}(B_L)}\leq\delta m_u(1),
\]
then
\begin{equation}\label{growth-moments}
 2m_u(1)\leq L^d m_u(1/L),\qquad
 \normav{\Pi_Cu}{B_1}\geq c\,m_u(1).
\end{equation}
\end{lemma}

\begin{proof}
If $m_u(1)=0$, then $m_u(L)=0$. Otherwise normalize $m_u(1)=1$.
First consider a $C$-harmonic function $h$ in $B_L$ with
$m_h(1)=1$ and $m_h(L)\leq2L^d$. Put $D_0=(\Lambda/\lambda)^{1/2}$
and take $L>D_0$. Set
\[
 v=h\circ T_C,\qquad P=\Pi_Ch .
\]
Since $B_{t/D_0}\subset T_CB_t\subset B_t$, we have
$m_v(D_0)\geq D_0^{-n/2}$ and $m_v(t)\leq D_0^{n/2}m_h(t)$.

The homogeneous terms of the harmonic expansion of $v$ are
orthogonal on each concentric ball. Hence $P$ is the sum of
the terms of degrees at most $k$, and
\[
 m_P(D_0)\leq D_0^k m_P(1),\qquad
 m_{v-P}(D_0)\leq(D_0/L)^{k+1}m_v(L).
\]
The second inequality follows first with any radius between
$D_0$ and $L$ in place of $L$, then by exhaustion. Consequently
\[
 D_0^{-n/2}
 \leq m_v(D_0)
 \leq D_0^k m_P(1)+2D_0^{n/2+k+1}L^{d-k-1}.
\]
Since $d<k+1$, we can choose $L$ so large that the last term
is less than $D_0^{-n/2}/2$. Orthogonality on $B_{1/L}$ now gives
\[
 c_0:=\tfrac12 D_0^{-n/2-k}
 <\normav{\Pi_Ch}{B_1}=m_P(1)
 \leq L^k m_v(1/L)\leq D_0^{n/2}L^k m_h(1/L).
\]
Since $d>k$, we may also require $2D_0^{n/2}L^{k-d}<c_0$,
so $L^dm_h(1/L)>2$. Both choices are uniform in $C$.

Fix this $L$ and take $c=c_0/2$. If the assertion fails, choose
normalized counterexamples with $\delta_i\downarrow0$ and pass
to a subsequence with $C_i\to C$. Lemma~\ref{periodic-lemma}
gives a $C$-harmonic limit $h$ with $m_h(1)=1$ and, by exhaustion,
$m_h(L)\leq2L^d$. We have $m_{u_i}(1/L)\to m_h(1/L)$ and
$u_i\circ T_{C_i}\to h\circ T_C$ in $L^2(B_1)$. For the latter
convergence use $\det T_{C_i}\geq D_0^{-n}$ to bound the
$L^2$ error from $u_i-h$, and uniform continuity of $h$ on
$\overline B_1$ for the change of matrix. Thus
$\Pi_{C_i}u_i\to\Pi_Ch$. Both inequalities in
\eqref{growth-moments} therefore hold for all large $i$,
a contradiction.
\end{proof}

\subsection{A uniform estimate for the truncated operators}
Let $L,\delta,c$ be as in Lemma~\ref{three} and put
$\varepsilon_d=\delta/L$. By \eqref{small}, there is an $R_0\geq1$
such that $\beta_A(R)<\varepsilon_d$ for $R\geq R_0$.
Set $R_j=R_0L^j$ for $j\geq0$. For every $j\geq1$, choose a periodic field
$D_j$ of period $\tau_j$ satisfying \eqref{ell} and
\[
 \tau_j\leq\varepsilon_d R_j,\qquad
 \avint_{B_{R_j}}|A-D_j|\,\dd x\leq\varepsilon_d .
\]
Write $C_j=\widehat D_j$. For each integer $J\geq1$ set
\[
 A^J(x)=
 \begin{cases}
 A(x),&|x|<R_J,\\
 C_J,&|x|\geq R_J ,
 \end{cases}
 \qquad A^\infty=A.
\]
Every rescaling $a=A^J(R_j\,\cdot)$, $j\geq0$, $1\leq J\leq\infty$,
satisfies the coefficient hypotheses of Lemma~\ref{three}. Indeed,
take
\[
 t=\min\{j+1,J\},\qquad r=R_t/R_j,\qquad D=D_t(R_j\,\cdot).
\]
Then $r\leq L$, the period is $\tau_t/R_j\leq\varepsilon_d r\leq\delta$,
and the mean error on $B_r$ is at most $\varepsilon_d$. If $r<L$,
then $t=J$ and $a=C_t=\widehat D$ outside $B_r$. At $j=0$ we always
have $t=1$. Thus the same moments
\[
 \Pi u:=\Pi_{C_1}[u(R_0\,\cdot)]
\]
serve for every truncation, even though the exterior matrices $C_J$
may vary.

Fix $q>n$ sufficiently close to $n$ that
\[
 (d-2)q/2>-n,\qquad (d-1)q>-n .
\]
Both inequalities are strict at $q=n$ since $d>0$.
For $R\geq1$, \eqref{data} gives
\begin{equation}\label{scaled-data}
 \|R^2 f(R\,\cdot)\|_{L^{q/2}(B_L)}
  +\|R F(R\,\cdot)\|_{L^q(B_L)}\leq K M R^d .
\end{equation}
In fact, after division by $R^d$ the pointwise bounds are
$M(R^{-1}+|y|)^{d-2}$ and $M(R^{-1}+|y|)^{d-1}$. The choice of
$q$ makes the corresponding powers integrable uniformly at zero.
Since $q/2>2n/(n+2)$ and $q>2$, Sobolev's inequality gives,
after increasing $K$,
\[
 \|R^2 f(R\,\cdot)+\diver_y(R F(R\,\cdot))\|_{H^{-1}(B_L)}
 \leq K M R^d .
\]

Suppose $L_{A^J}u=f+\diver F$ on $\R^n$ and $m_u(R)=O(R^d)$.
Put $b_j=R_j^{-d}m_u(R_j)$. We claim that
\begin{equation}\label{moment-estimate}
 S:=\sup_{j\geq0}b_j
 \leq \max\{KM/\delta,c^{-1}R_0^{-d}\normav{\Pi u}{B_1}\}.
\end{equation}
The growth bound makes $S$ finite. If \eqref{moment-estimate}
fails, choose $j$ with $b_j$ larger than both $S/2$ and the
right-hand side of \eqref{moment-estimate}. For
$v=u(R_j\,\cdot)$ and $a=A^J(R_j\,\cdot)$ we have
\[
 \frac{m_v(L)}{m_v(1)}
 =L^d\frac{b_{j+1}}{b_j}<2L^d,\qquad
 \frac{\|L_av\|_{H^{-1}(B_L)}}{m_v(1)}
 \leq \frac{KM}{b_j}<\delta .
\]
For $j\geq1$, the first inequality in \eqref{growth-moments}
gives $b_{j-1}\geq2b_j>S$. For $j=0$, the second gives
$b_0\leq c^{-1}R_0^{-d}\normav{\Pi u}{B_1}$.
Both contradict the choice of $j$.

\subsection{Prescribing the moments}

\begin{proof}[Proof of Proposition~\ref{prop:moments}]
Take $C=C_1$. Applying \eqref{moment-estimate} with $J=\infty$
to a difference of solutions proves uniqueness.

For finite $J$, put $f_J=f\mathbf 1_{B_{R_J}}$ and
$F_J=F\mathbf 1_{B_{R_J}}$, taking the divergence of $F_J$ in
the sense of distributions. For a $C_J$-harmonic polynomial $p$
of degree at most $k$, seek $U_J(p)=p+z$ with
\begin{equation}\label{correction}
 L_{A^J}z=f_J+\diver\bigl(F_J+(C_J-A^J)\nabla p\bigr),
 \qquad z\in D^{1,2}(\R^n).
\end{equation}
The two terms inside the divergence are compactly supported
and belong to $L^2$. Since $f_J\in L^{2n/(n+2)}$ and $n\geq3$,
Sobolev's inequality and the Lax--Milgram theorem give a unique
$z$.
Using $L_{C_J}p=0$ in \eqref{correction} and applying H\"older's
inequality to $z$, we obtain
\[
 L_{A^J}U_J(p)=f_J+\diver F_J,\qquad
 m_z(R)\leq |B_R|^{-(n-2)/(2n)}\|z\|_{L^{2n/(n-2)}(\R^n)} .
\]
In particular $m_{U_J(p)}(R)=O(R^d)$.

By uniqueness the map $p\mapsto\Pi U_J(p)$ is affine. It is
injective. Indeed, equal moments imply equal solutions by
\eqref{moment-estimate} applied to their difference. The
difference of the two polynomials must then lie in
$L^{2n/(n-2)}(\R^n)$ and hence vanish. The change of variables
$x=T_{C_J}y$ identifies the domain of the map with
$\mathscr Y_k$, of dimension $N_k$ by \eqref{number}. Thus the map
is onto, and we can choose $p_J$ with $\Pi U_J(p_J)=H$.

The truncated data satisfy \eqref{data} with the same $M$.
Consequently \eqref{moment-estimate} bounds $u_J=U_J(p_J)$
in $L^2$ on every fixed ball uniformly in $J$. On that ball
the coefficients and data agree with $A,f,F$ for all sufficiently
large $J$. The cutoff estimate in the proof of
Lemma~\ref{periodic-lemma} gives local $H^1$ bounds. Passing to a
diagonal subsequence, we obtain weak $H^1_{\loc}$ and strong
$L^2_{\loc}$ convergence to an entire weak solution $u$ of
$L_Au=f+\diver F$ with $\Pi u=H$. Passing to the limit at each
$R_j$ in \eqref{moment-estimate} and using
$m_u(R)\leq L^{n/2}m_u(R_{j+1})$ for $R_j\leq R\leq R_{j+1}$ gives
\[
 m_u(R)\leq K_1\bigl(M+R_0^{-d}\normav{H}{B_1}\bigr)R^d
 \qquad(R\geq R_0).
\]
The interior bound \cite[Theorem~8.17]{GT} applied to $u$ and
$-u$, with exponent $2$ for the solution, yields
\[
 \operatorname*{ess\,sup}_{B_{R/2}}|u|
 \leq K_2\left(m_u(R)
       +R^{2-2n/q}\|f\|_{L^{q/2}(B_R)}
       +R^{1-n/q}\|F\|_{L^q(B_R)}\right).
\]
Estimate \eqref{scaled-data} bounds the last two terms by
$KMR^d$. Taking $R=2R_0$ on $B_{R_0}$ and $R=2^{j+2}R_0$ on
$B_{2^{j+1}R_0}\setminus B_{2^jR_0}$ for $j\geq0$ gives
\eqref{moments:bound}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{orders}]
For $f=0$ and $F=0$, Proposition~\ref{prop:moments} shows that
$\Pi:\cH_d(A)\to\mathscr Y_k$ is a linear isomorphism. This
proves \eqref{dim}. For general data take $H=0$ to obtain a
solution $u_0$ satisfying \eqref{source}. The solutions of growth
at most $d$ form the affine space $u_0+\cH_d(A)$.
\end{proof}

\subsection{Proofs of the corollaries}\label{sec:corollaries}

\begin{proof}[Proof of Corollary~\ref{vanish}]
Under \eqref{zero}, Theorem~\ref{orders} applies at every positive
noninteger order. For each integer $k\geq0$ the spaces $\cH_d(A)$,
$k<d<k+1$, are nested and have the same finite dimension $N_k$,
so they coincide. Since $N_k\to\infty$, the space of $A$-harmonic
functions of polynomial growth is infinite dimensional.

For $1<d<2$ the common space has dimension $N_1=n+1$.
Extend $1$ to a basis $1,u_1,\ldots,u_n$.
For $2<d<3$ the data $f=1$, $F=0$ satisfy \eqref{data}. The
nonempty affine spaces $\mathcal P_d(A;1)$ are nested and have
dimension $N_2$, so they too coincide. Any $v$ in this common space,
together with the $u_i$ above, satisfies \eqref{near1}--\eqref{near2}
for $0<\epsilon<1$ and hence for every $\epsilon>0$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{constant}]
By \eqref{ell} and \eqref{convergence},
$\lambda I\leq A_\infty\leq\Lambda I$. The constant field
$A_\infty$ is admissible in \eqref{varying-error} for every
period. Letting the period tend to zero gives, for $0<r<R$,
\[
 \beta_A(R)\leq\avint_{B_R}|A-A_\infty|\,\dd x
 \leq 2\sqrt n\,\Lambda\left(\frac rR\right)^n
       +\operatorname*{ess\,sup}_{|x|\geq r}|A(x)-A_\infty|.
\]
Letting first $R\to\infty$ and then $r\to\infty$ gives
\eqref{zero}. The assertions follow from Corollary~\ref{vanish}
and interior elliptic regularity.
\end{proof}

\section{Integer growth orders and varying periods}\label{sec:endpoints}

We construct a smooth field converging uniformly to $I$ at
infinity for which both \eqref{near1} and \eqref{near2} fail
at $\epsilon=0$. We then recover the integer orders under an
algebraic rate of convergence. The final example shows why
the periods in \eqref{varying-error} may need to grow without bound.

\begin{proposition}\label{prop:endpoints}
For each $n\geq3$ there is a smooth symmetric uniformly elliptic
field $A$ on $\R^n$ with $A(x)\to I$ uniformly as $|x|\to\infty$
such that
\[
 \cH_1(A)=\spanof\{1\},\qquad \mathcal P_2(A;1)=\varnothing .
\]
\end{proposition}

\subsection{The linear and quadratic orders}
\begin{proof}[Proof of Proposition~\ref{prop:endpoints}]
Consider the field $B$ and the density $\rho$ given by
\[
 B(r\omega)=\omega\otimes\omega+\beta(r)(I-\omega\otimes\omega),
 \qquad \rho(r,\omega)=1+\gamma(r)\varphi(\omega),
\]
where $\varphi$ is a real spherical harmonic of degree two with
$\|\varphi\|_\infty=1$. Take smooth radial functions $\beta\geq1$,
$0\leq\gamma\leq1/2$ with $(\beta,\gamma)=(1,0)$ near zero and
\[
 \beta(r)=1+\frac{1}{\log r},\qquad
 \gamma(r)=\frac{1}{2\sqrt{\log r}}\qquad(r\geq e^2).
\]
Set $B(0)=I$ and $\rho(0)=1$. The tangential coefficient
$\beta$ rules out nonconstant $B$-harmonic functions of linear
growth. To rule out quadratic growth for the Poisson equation
we use the slower decay of $\gamma$ in the mode of degree two.

Since $\rho(r,\cdot)\to1$ in $C^1(\Sph)$, Lemma~\ref{joint:volume}
gives a smooth bi-Lipschitz map $F$ with $F(0)=0$,
$F^*(\rho\,\dd x)=\dd y$ and $DF(y)\to I$. Set
\[
 A(y)=\det DF(y)\,DF(y)^{-1}B(F(y))DF(y)^{-\mathsf T}.
\]
Then $A$ is smooth, symmetric and uniformly elliptic, and
$A(y)\to I$. For $u=w\circ F$ and $\zeta=\xi\circ F$,
$\xi\in C_c^\infty(\R^n)$, we have
\[
 \int A\nabla u\cdot\nabla\zeta\,\dd y
 =\int B\nabla w\cdot\nabla\xi\,\dd x,\qquad
 \int\zeta\,\dd y=\int\rho\xi\,\dd x .
\]
Thus composition with $F$ takes the weak solutions of
$L_Bw=b\rho$ bijectively onto those of $L_Au=b$, $b\in\{0,1\}$,
and preserves growth orders since $|F(y)|\asymp|y|$.

Every weak solution of $L_Bw=b\rho$ is smooth. The radial
and tangential components of $B\nabla w$ are $w_r$ and
$\beta(r)r^{-1}\nabla_{g_0}w$, respectively. Hence for $r>0$,
\[
 L_Bw=w_{rr}+\frac{n-1}{r}w_r+\frac{\beta(r)}{r^2}\Delta_{g_0}w .
\]
For a nonzero spherical harmonic $Y$ of degree $\ell\geq1$ put
\[
 W(r)=\frac{\langle w(r,\cdot),Y\rangle_{\mathscr H}}{\|Y\|_2^2}
     =r^\ell z(\log r),\qquad
 g_Y(r)=b\,\frac{\langle\rho(r,\cdot),Y\rangle_{\mathscr H}}{\|Y\|_2^2}.
\]
The radial equation
\[
 W''+\frac{n-1}{r}W'
    -\frac{\ell(\ell+n-2)\beta(r)}{r^2}W=g_Y(r)
\]
becomes, with $t=\log r$,
\begin{equation}\label{eq:radial-mode}
 z''+(2\ell+n-2)z'
 =\ell(\ell+n-2)(\beta(e^t)-1)z+e^{(2-\ell)t}g_Y(e^t).
\end{equation}
If the right-hand side is at least $c/t$ for some $c>0$ and
all large $t$, then $z$ cannot stay bounded as $t\to\infty$.
Indeed, one integration gives
$z'+(2\ell+n-2)z\geq c\log t-C$, so boundedness of $z$ would
force $z'(t)\to+\infty$.

Suppose first that $b=0$ and $w=O(r)$. Then $z$ is bounded as
$t\to\infty$. Near the origin $w$ is Euclidean harmonic, so $z$
is constant for all sufficiently negative $t$. If this constant
is zero, uniqueness for \eqref{eq:radial-mode} gives $z\equiv0$.
Otherwise normalize the constant to one. On the interval where
$z$ remains positive, \eqref{eq:radial-mode} gives
$(e^{(2\ell+n-2)t}z')'\geq0$. Since $z'$ vanishes initially,
we have $z'\geq0$ until a possible first zero, which is thereby
excluded. Thus $z\geq1$ everywhere. For $t\geq2$ the right-hand side
of \eqref{eq:radial-mode} is therefore at least
$\ell(\ell+n-2)/t$, a contradiction. All positive-degree
coefficients vanish. The remaining radial solution is constant,
since $(r^{n-1}w_r)'=0$ and $w$ is smooth at zero.

Now suppose $b=1$ and $w=O(r^2)$. Take $Y=\varphi$, so that
$\ell=2$, $g_Y=\gamma$, and $z$ is bounded as $t\to\infty$.
For large $t$ the right-hand side of \eqref{eq:radial-mode} is
\[
 \frac{2n}{t}z(t)+\frac1{2\sqrt t}\geq\frac1{4\sqrt t}.
\]
This is again at least $c/t$, a contradiction.
\end{proof}

\subsection{Algebraic convergence}
For a constant positive definite matrix $C$, let $\mathscr P_k(C)$
denote the space of homogeneous $C$-harmonic polynomials of degree
$k$. When the convergence in \eqref{convergence} is algebraic,
we can prescribe any such polynomial as the leading term at infinity.

\begin{corollary}\label{decay}
Assume \eqref{ell} and, for some $\delta>0$,
\[
 |A(x)-A_\infty|\leq K(1+|x|)^{-\delta}
\]
with $A_\infty$ constant positive definite. For every integer
$k\geq1$ and $0<\eta<\min\{\delta,1\}$, there is a linear map
$P\mapsto U_P$ from $\mathscr P_k(A_\infty)$ to $\cH_k(A)$ with
\[
 U_P(x)=P(x)+O\bigl((1+|x|)^{k-\eta}\bigr).
\]
Moreover,
\[
 \dim\cH_d(A)=N_{\lfloor d\rfloor}\qquad(d\geq0).
\]
For each such $\eta$, there is also a solution of $L_Av=1$ with
\begin{equation}\label{quadratic-asymptotics}
 v(x)=\frac{|x|^2}{2\tr A_\infty}
              +O\bigl((1+|x|)^{2-\eta}\bigr).
\end{equation}
\end{corollary}

\begin{proof}
The proof of Corollary~\ref{constant} gives \eqref{zero}.
Fix $k\geq1$ and $\eta$ as above, and put $d=k-\eta\in(k-1,k)$.
For any homogeneous polynomial $P$ of degree $k$ set
\[
 F_P=(A_\infty-A)\nabla P
     =O\bigl((1+|x|)^{k-1-\delta}\bigr)
     =O\bigl((1+|x|)^{d-1}\bigr).
\]
Choose the moments in Proposition~\ref{prop:moments} once for
this $d$. Let $z_P$ be the unique solution of
$L_A z_P=\diver F_P$ with zero moments and $m_{z_P}(R)=O(R^d)$.
Uniqueness gives $z_0=0$ and linearity of $P\mapsto z_P$, while
\eqref{moments:bound} gives $z_P(x)=O((1+|x|)^d)$. Hence
\[
 U_P=P+z_P,\qquad L_AU_P=L_{A_\infty}P
\]
in the weak sense. For $P\in\mathscr P_k(A_\infty)$ this gives
the required map. Taking $k=2$ and $P=|x|^2/(2\tr A_\infty)$ gives
\eqref{quadratic-asymptotics}.

For $P\in\mathscr P_k(A_\infty)$ we have
$R^{-k}U_P(R\,\cdot)\to P$ in $L^2(B_1)$, whereas the same
rescaling sends every member of $\cH_{k-1}(A)$ to zero.
Thus $P\mapsto U_P$ induces an injection
\[
 \mathscr P_k(A_\infty)\longrightarrow
             \cH_k(A)/\cH_{k-1}(A).
\]
By a linear change of variables,
$\sum_{j=0}^k\dim\mathscr P_j(A_\infty)=N_k$.
Corollary~\ref{vanish} gives the noninteger orders. Summing the
lower bounds, including the constants, gives for every integer $k\geq0$
\[
 N_k\leq\dim\cH_k(A)\leq\dim\cH_{k+1/2}(A)=N_k .
 \qedhere
\]
\end{proof}

\subsection{Approximation with unbounded periods}
Condition \eqref{zero} holds if the mean approximation error tends
to zero for a fixed period. It also holds if
$\avint_{B_R}|A-(A)_{B_R}|\,\dd x\to0$, since the constant
matrix $(A)_{B_R}=\avint_{B_R} A\,\dd x$ is admissible for every
period. By the triangle inequality a compactly supported
perturbation preserving \eqref{ell} changes $\beta_A(R)$ by
$O(R^{-n})$. In the next example any choice of periods giving
vanishing mean error must tend to infinity.

\begin{proposition}\label{period:example}
Take $\lambda=1$, $\Lambda=5$ and
$A(x)=\bigl(3+\sin(2\pi x_1)+\sin(2\pi\sqrt2\,x_1)\bigr)I$.
Then $I\leq A\leq5I$ and $\beta_A(R)=O(R^{-1/3})$. Yet for
each $T_0>0$,
\[
 \inf_{\substack{0<T\leq T_0\\B\in\mathcal A_{1,5}}}
 \avint_{B_R}|A(x)-B(x/T)|\,\dd x
 \geq \frac{\sqrt n}{2}-O_{n,T_0}(R^{-1}).
\]
\end{proposition}

\begin{proof}
For $R>1$ choose a positive integer $j$ with
\[
 R^{2/3}\leq p+q\sqrt2=(1+\sqrt2)^j<(1+\sqrt2)R^{2/3},
 \qquad p,q\in\mathbb N .
\]
Since $|p-q\sqrt2|=(1+\sqrt2)^{-j}$, we have $q\asymp R^{2/3}$
and $|\sqrt2-p/q|\leq q^{-2}$. Replacing $\sqrt2$ by $p/q$
in $A$ gives a $q$-periodic field with the same ellipticity
bounds, so
\[
 \beta_A(R)\leq q/R+2\pi\sqrt n\,R|\sqrt2-p/q|=O_n(R^{-1/3}).
\]

For the lower bound fix $0<T\leq T_0$ and $B\in\mathcal A_{1,5}$.
Put $a(x)=\tr A(x)/n$ and $b(x)=\tr B(x/T)/n$. We have
\[
 c_{T_0}:=\inf_{0<s\leq T_0}
       \max_{\nu\in\{1,\sqrt2\}}\frac{|e^{2\pi i\nu s}-1|}{s}>0.
\]
Indeed, the maximum tends to $2\pi\sqrt2$ at zero and is
positive for $s>0$ since $s$ and $\sqrt2\,s$ cannot both be
integers. Choose $\nu$ attaining the maximum at $s=T$.
Translation by $Te_1$ leaves $b$ invariant, so
\[
 c_{T_0}T\left|\avint_{B_R} b(x)e^{2\pi i\nu x_1}\,\dd x\right|
 \leq 5\,\frac{|(B_R+Te_1)\mathbin\triangle B_R|}{|B_R|}
 \leq C_n T/R .
\]
Thus the average on the left is $O_{n,T_0}(R^{-1})$ uniformly
even as $T\downarrow0$. For $t\ne0$ the divergence theorem gives
$\bigl|\avint_{B_R}e^{itx_1}\,\dd x\bigr|\leq n/(|t|R)$.
Expanding the sines and using $|A(x)-B(x/T)|\geq\sqrt n\,|a-b|$
now gives
\[
 \avint_{B_R}|A(x)-B(x/T)|\,\dd x
 \geq\sqrt n\,\avint_{B_R}(a-b)\sin(2\pi\nu x_1)\,\dd x
 =\frac{\sqrt n}{2}+O_{n,T_0}(R^{-1}).
\]
The implied constant is independent of $B$ and $T$.
\end{proof}

\clearpage

\subsection*{Use of AI}
The authors directed this research and used AI to develop and test
arguments, identify gaps in proofs, and prepare the manuscript.

\end{document}